\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[a4paper,top=2.85cm,bottom=2.85cm,left=3.05cm,right=3.05cm,heightrounded]{geometry}
\usepackage[T1]{fontenc}
\IfFileExists{infwarerr.sty}{}{\expandafter\def\csname ver@epstopdf-base.sty\endcsname{}}
\usepackage{amsmath,amsthm,array,tabularx,longtable,graphicx,url}
\usepackage{stix2}

\AtBeginDocument{%
  \setlength{\abovedisplayskip}{11pt plus 3pt minus 2pt}%
  \setlength{\belowdisplayskip}{11pt plus 3pt minus 2pt}%
  \setlength{\abovedisplayshortskip}{7pt plus 2pt minus 1pt}%
  \setlength{\belowdisplayshortskip}{9pt plus 2pt minus 1pt}%
}
\makeatletter
\let\orig@itemize\itemize
\def\itemize{\orig@itemize\setlength{\itemsep}{4pt plus 1pt}\setlength{\topsep}{8pt plus 2pt}}
\let\orig@enumerate\enumerate
\def\enumerate{\orig@enumerate\setlength{\itemsep}{4pt plus 1pt}\setlength{\topsep}{8pt plus 2pt}}

\def\section{\@startsection{section}{1}%
  \z@{2.2\linespacing\@plus\linespacing}{1.0\linespacing}%
  {\normalfont\large\scshape\centering}}
\def\subsection{\@startsection{subsection}{2}%
  \z@{1.5\linespacing\@plus.5\linespacing}{0.55\linespacing}%
  {\normalfont\normalsize\bfseries}}
\def\subsubsection{\@startsection{subsubsection}{3}%
  \z@{1.1\linespacing\@plus.4\linespacing}{0.35\linespacing}%
  {\normalfont\normalsize\itshape}}

\renewenvironment{proof}[1][\proofname]{\par
  \pushQED{\qed}%
  \normalfont\topsep10\p@\@plus3\p@\relax
  \trivlist
  \item[\hskip\labelsep\itshape #1\@addpunct{.}]\ignorespaces
}{%
  \popQED\endtrivlist\addvspace{6pt plus 2pt}%
}

\def\@settitle{\begin{center}\baselineskip17pt\Large\bfseries
  \@title\end{center}}
\def\@setauthors{\begin{center}\vspace{12pt}\normalsize\scshape
  Lucas Duchet-Annez\end{center}}
\makeatother

\newcommand{\toprule}{\noalign{\hrule height 0.9pt}\noalign{\vskip 4pt}}
\newcommand{\midrule}{\noalign{\vskip 3pt}\noalign{\hrule height 0.45pt}\noalign{\vskip 4pt}}
\newcommand{\bottomrule}{\noalign{\vskip 3pt}\noalign{\hrule height 0.9pt}}

\newcommand{\secguide}[1]{%
  \par\medskip\noindent{\small\emph{#1}}\par\bigskip\noindent\ignorespaces}

\newcommand{\partbanner}[3]{%
  \clearpage
  \thispagestyle{plain}
  \vspace*{2.6em}
  \begin{center}
    {\footnotesize\textsc{#1}}\\[8pt]
    {\Large\bfseries #2}\\[12pt]
    \rule{0.35\textwidth}{0.5pt}\\[12pt]
    \begin{minipage}{0.82\textwidth}\centering\small\itshape #3\end{minipage}
  \end{center}
  \vspace{2.2em}
  \addcontentsline{toc}{part}{#1.\enspace #2}
}

\newtheoremstyle{plainopen}
  {12pt plus 3pt minus 2pt}% Space above
  {11pt plus 3pt minus 2pt}% Space below
  {\itshape}% Body font
  {}% Indent
  {\bfseries}% Head font
  {.}% Punctuation
  {0.6em}% Space after head
  {}% Head spec
\newtheoremstyle{defopen}
  {12pt plus 3pt minus 2pt}% Space above
  {11pt plus 3pt minus 2pt}% Space below
  {\normalfont}% Body font
  {}% Indent
  {\bfseries}% Head font
  {.}% Punctuation
  {0.6em}% Space after head
  {}% Head spec

\theoremstyle{plainopen}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{defopen}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{hypothesis}[theorem]{Hypothesis}
\newtheorem{example}[theorem]{Example}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}

\newcommand{\Z}{\mathbf Z}
\newcommand{\Q}{\mathbf Q}
\newcommand{\R}{\mathbf R}
\newcommand{\C}{\mathbf C}
\newcommand{\F}{\mathbf F}
\newcommand{\A}{\mathbf A}
\newcommand{\N}{\mathbf N}
\newcommand{\Gm}{\mathbf G_m}
\newcommand{\PP}{\mathbf P}
\newcommand{\OO}{\mathcal O}

\newcommand{\Fb}{{\overline{\mathbf F}}}

\newcommand{\cA}{\mathcal A}

\newcommand{\cF}{\mathcal F}
\newcommand{\cG}{\mathcal G}
\newcommand{\cH}{\mathcal H}

\newcommand{\cK}{\mathcal K}
\newcommand{\cL}{\mathcal L}
\newcommand{\cO}{\mathcal O}
\newcommand{\cP}{\mathcal P}
\newcommand{\cS}{\mathcal S}
\newcommand{\cT}{\mathcal T}
\newcommand{\cU}{\mathcal U}

\newcommand{\bY}{\mathbf Y}
\newcommand{\bU}{\mathbf U}
\newcommand{\bV}{\mathbf V}
\newcommand{\bB}{\mathbf B}
\newcommand{\bX}{\mathbf X}

\newcommand{\Spec}{\operatorname{Spec}}
\newcommand{\Spf}{\operatorname{Spf}}

\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\End}{\operatorname{End}}
\newcommand{\Aut}{\operatorname{Aut}}
\newcommand{\Gal}{\operatorname{Gal}}
\newcommand{\GL}{\mathrm{GL}}

\newcommand{\PGL}{\mathrm{PGL}}
\newcommand{\Sym}{\operatorname{Sym}}

\newcommand{\tr}{\operatorname{tr}}
\newcommand{\im}{\operatorname{im}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\Frob}{\mathrm{Frob}}
\newcommand{\Frac}{\operatorname{Frac}}
\newcommand{\et}{\mathrm{\acute et}}
\newcommand{\cont}{\mathrm{cont}}
\newcommand{\WR}{\mathrm{WR}}
\newcommand{\aut}{\mathrm{aut}}

\newcommand{\FEt}{\mathrm{FEt}}
\newcommand{\FLC}{\mathrm{FLC}}
\newcommand{\Fin}{\mathrm{Fin}}
\newcommand{\Set}{\mathrm{Set}}
\newcommand{\Sup}{\mathrm{Sup}}
\newcommand{\Sel}{\mathrm{Sel}}
\newcommand{\Lax}{\operatorname{Lax}}
\newcommand{\Obs}{\operatorname{Obs}}
\newcommand{\ph}{\varphi}
\newcommand{\mat}[1]{\begin{pmatrix}#1\end{pmatrix}}
\newcommand{\xhookrightarrow}[1]{\lhook\joinrel\xrightarrow{#1}}

\title[Obstructions and substitutes for absolute shtukas]{Obstructions and Ringed-Topos Substitutes\\
for Absolute Shtukas over $\Z[1/S]$}
\author{Lucas Duchet-Annez}
\address{ORCID 0009-0000-3038-308X}
\date{December 2026}
\begin{document}

\begin{abstract}
In the function-field Langlands programme, moduli of shtukas with several legs
live over powers $X^I$ of a curve, and Drinfeld's lemma identifies finite
\'etale covers of $X^I$ with partial Frobenius descent data with finite
continuous $\pi_1(X)^I$-sets. Over $R=\Z[1/S]$, with
$\Pi=\pi_1^{\et}(\Spec R)$, no deeper base beneath $\Spec\Z$ is known. This
paper proves a sharp delimitation of what an intrinsic global two-leg base
cannot be (Part~I), and constructs and analyzes ringed-topos substitutes that
realize the surviving relaxation (Part~II).

In Part~I we formulate nine independence requirements \textup{(S1)--(S9)} and
prove four groups of obstructions. First, any profinite two-leg group
satisfying the group-theoretic shadow \textup{(D)} of Drinfeld's lemma carries
an \emph{arithmetic signature}: for $p\in S$, $\ell\notin S$ and
$h_\ell<\infty$, the $p$-adic first homology along cyclotomic towers grows at
least as $r_2(F)+1$ while the $\ell$-adic homology stays bounded by $h_\ell$;
pieces with no invariant $p$-adic functionals force this excess into the
non-geometric quotient. Second, for morphism legs over a base $\mathfrak B$,
two formal principles \textup{(Mono)} and \textup{(Loc)} force coinciding or
decomposition-group legs across stacks over $\Z$, generic fibres of
prismatization-type stacks, two regimes of Clausen--Scholze analytic stacks,
non-principal ultrapowers of $R$, and the arithmetic and scaling sites of
Connes--Consani (whose fundamental groups are abelian), while cleanly
separating morphism legs from Drinfeld's twisted legs. Third, prime-by-prime
crystalline Frobenius data for $\GL_2$ and $\GL_3$ leave $2^{\aleph_0}$
systems even after imposing integrality and exact Weil--Ramanujan purity,
against $\aleph_0$ motivic or automorphic systems; connections and
$\delta$-structures over $R$ add no coupling. Fourth, finite-prime
perturbations destroy functional equations, and both the automorphic and
$\ell$-adic Galois loci are countable with empty interior and invisible to
every condition depending on finitely many primes, including compactly
supported prime-orbit tests modelled on Connes' trace formula.

In Part~II we build the surviving relaxation---keeping moving Cartier legs and
closed collisions while supplying marked local rings. First, for any finite
set $I$ we construct a ringed position topos $\bY_I\simeq\bY_1\times_{\bB}
\cdots\times_{\bB}\bY_1$ carrying Cartier sections $y_i$ and marked local
rings $\cK_i$, and prove via a free integral chart and K\"unneth descent that
$\Fin_{\cont}(\Pi^I)\simeq\FLC(\bY_I)\simeq\FLC(\bU_I)\simeq\FLC(\bV_I)$,
with closed repetition locus carrying the diagonal action and commuting
partial transports acting by Frobenius at returns. Second, on an open of a
proper incidence space built from symmetric powers of a modular curve glued
along Hecke correspondences, collision of two rows realizes the rank-two
Clebsch--Gordan exact sequence without choosing eigenforms or projectors.
Third, for rank-two polynomial closings with supplied local crystalline
references, the groupoid with chosen comparison witnesses is a stack for the
arithmetic fpqc topology, whereas requiring only existence of comparisons gives
a prestack whose stackification adds objects already over $\Z_5$, with the
obstruction classified by a torsor under the reference automorphism sheaf.
\end{abstract}

\maketitle
\tableofcontents

%======================================================================
\section{Introduction}\label{sec:intro}
%======================================================================

\subsection{The problem}
Let $X$ be a smooth projective curve over $\F_q$. V.~Lafforgue's construction
of the automorphic-to-Galois direction of the Langlands correspondence rests on
moduli of shtukas with legs indexed by a finite set $I$. These live over
$X^I$, and their cohomology carries commuting \emph{partial Frobenii}.
Drinfeld's lemma identifies finite \'etale covers of $X^I$ equipped with
compatible partial Frobenius descent data with continuous finite
$\pi_1(X)^I$-sets (see \cite{SW}, Lecture~XVI); along a diagonal
$X\subset X^2$ where two legs collide, only the diagonal action survives
(fusion).

Over a number field no such base is known. Fix a finite set $S$ of places of
$\Q$ containing $\infty$, put $R=\Z[1/S]$ (inverting the finite primes in
$S$), let $\Q_S$ be the maximal extension of $\Q$ unramified outside $S$, and
put
\[
  \Pi:=\Gal(\Q_S/\Q)=\pi_1^{\et}(\Spec R).
\]
An ``absolute shtuka'' with two legs at distinct primes $p\neq\ell$ would
require a deeper base $\mathfrak B$ playing the role of $\Spec\F_q$, an
incarnation $B\to\mathfrak B$ of $\Spec R$ with $\pi_1(B)\cong\Pi$, and a
product $B\times_{\mathfrak B}B$ whose partial-Frobenius quotient has
fundamental group $\Pi\times\Pi$. The naive base $\mathfrak B=\Spec\Z$ fails
immediately because $R\otimes_\Z R=R$, so the two legs coincide.

This paper brings together both sides of an investigation into this problem.
\emph{Part~I} states precise independence requirements \textup{(S1)--(S9)}
that an intrinsic global two-leg base must meet, proves that a wide range of
existing geometric frameworks fail them, and shows that the naive
prime-by-prime crystalline fallback leaves the arithmetic underdetermined by a
continuum. \emph{Part~II} constructs and analyzes the concrete relaxation left
open by Part~I: a ringed position topos $\bY_I$ with supplied marked local
rings, a proper Hecke incidence space realizing rank-two fusion, and an fpqc
descent theory (with its exact torsor obstruction) for rank-two polynomial
closings. \emph{We do not construct an intrinsic theory of absolute shtukas
over $\Z[1/S]$;} Section~\ref{sec:viability} states explicitly what is not
claimed and what an unrelaxed solution would still require.

\subsection{Main results}

\subsubsection*{Part I: Obstructions and underdetermination}
Section~\ref{sec:axioms} states the requirements \textup{(S1)--(S9)} and their
two formal cores: the Drinfeld-type condition~\textup{(D)} on a profinite
group with two legs, and the morphism form \textup{(S8$_{\mathrm{mor}}$)} of
the requirement that relations between primes be produced by geometry.

\begin{enumerate}
\item[\textbf{Theorem A}] \textbf{(Arithmetic signature,
Theorems~\ref{thm:signature} and~\ref{thm:pieces}).} \emph{If a profinite
group $G$ with two legs $G\to\Pi$ satisfies \textup{(D)}, then for $p\in S$,
$\ell\notin S$ and every finite Galois $F\subset\Q_S$, the leg-one kernel
$\widetilde U_F$ over $F$ satisfies
$\dim H_1(\widetilde U_F,\Q_p)\ge r_2(F)+1$ and
$\dim H_1(\widetilde U_F,\Q_\ell)\le h_\ell$. When $h_\ell<\infty$, any system
of pieces carrying no invariant $p$-adic functionals leaves this unbounded
excess in the non-geometric quotient $\Delta^F$.}

\item[\textbf{Theorem B}] \textbf{(Coinciding legs and local legs,
Theorems~\ref{thm:mono}, \ref{thm:loc}, \ref{thm:syn}, \ref{thm:analytic},
\ref{thm:ultra} and~\ref{thm:scaling}).} \emph{For morphism legs over
$\mathfrak B$, whenever the finite \'etale theory of $B$ is pulled back from a
subterminal object over $\mathfrak B$, the two legs coincide \textup{(Mono)};
whenever it is pulled back from a completion $\Spec O_v$, each leg lands in
$D_v\subsetneq\Pi$ for $23\in S$ \textup{(Loc)}. Corollaries cover stacks over
$\Z$, generic fibres of prismatization-type stacks (with generic fibre
$\Spec\Q$, $B\mathbf G_{m,\Q}$ or $[\A^1/\Gm]_\Q$), two regimes of Clausen--Scholze
analytic stacks, non-principal ultrapowers of $R$, and the arithmetic and
scaling sites of Connes--Consani (whose fundamental groups are abelian).
Twisted legs, as in Drinfeld's lemma, lie outside this hypothesis
(Remark~\ref{rem:twisted}).}

\item[\textbf{Theorem C}] \textbf{(Continuum of prime-by-prime Frobenius data,
Theorems~\ref{thm:continuum} and~\ref{thm:WR}).} \emph{Prime-by-prime
crystalline Frobenius data for $\GL_2$ and $\GL_3$ yield $2^{\aleph_0}$
sequences of characteristic polynomials, still $2^{\aleph_0}$ after imposing
integrality and exact Weil--Ramanujan purity, against $\aleph_0$ motivic or
automorphic systems. Relative connections and $\delta$-structures over $R$ add
no coupling (Proposition~\ref{prop:connections}), and field points do not
detect central torsor twists (Proposition~\ref{prop:nodal}).}

\item[\textbf{Theorem D}] \textbf{(Rigidity of the automorphic and Galois
loci, Theorem~\ref{thm:perturb}, Corollary~\ref{cor:invisible},
Proposition~\ref{prop:semilocal}, Theorems~\ref{thm:comparison}
and~\ref{thm:autlocus}).} \emph{Changing a system at finitely many primes
destroys every functional equation with fixed archimedean and $S$-factors; the
automorphic locus $\mathcal L_{\aut}$ has empty interior and is invisible to
every condition depending on finitely many primes, including compactly
supported prime-orbit tests modelled on Connes' trace formula; and the locus
$\mathcal L_{\mathrm{Gal},\ell}$ carrying an $\ell$-adic Galois representation
is countable with empty interior.}
\end{enumerate}

\subsubsection*{Part II: Ringed-topos substitutes, fusion, and descent}

\begin{enumerate}
\item[\textbf{Theorem E}] \textbf{(Ringed position topos,
Theorems~\ref{thm:fin} and~\ref{thm:transport}).} \emph{For every finite set
$I$, the position topos $\bY_I$ of Definition~\ref{def:Y} is the iterated
$2$-fibre product $\bY_1\times_{\bB}\cdots\times_{\bB}\bY_1$ over a base topos
$\bB$. It carries an internal ring $\cH$ with Cartier sections $y_i$ and
marked local rings $\cK_i$ over $\cH/(y_i)$. Pullback along the $\cK_i$ gives
equivalences
\[
  \Fin_{\cont}(\Pi^I)\xrightarrow{\ \sim\ }\FLC(\bY_I)
  \xrightarrow{\ \sim\ }\FLC(\bU_I)\xrightarrow{\ \sim\ }\FLC(\bV_I)
\]
onto the whole space, the open $\bU_I$ of distinct sources and the open
$\bV_I$ of disjoint orbits. The repetition locus is the largest closed
subtopos inside the equaliser of the sections and carries the diagonal action.
Commuting partial transports exist; at a $k$-fold return in residue
characteristic $p$, the $i$-th transport acts by the $p^k$-th power on
arithmetic sheets and trivially in the other slots.}

\item[\textbf{Theorem F}] \textbf{(Fusion on a proper incidence space,
Theorems~\ref{thm:incidence} and~\ref{thm:fusion}).} \emph{Let $X/k$ be a
curve in characteristic zero with Hecke data satisfying \textup{(H0)--(H1)} of
Section~\ref{sec:fusion} and $n\ge\max(2,(m+1)/2)$. The open $W_\rho$ in the
proper incidence space $P$ has lowest interior cohomology
$\bigotimes_{R\in\rho,\cT}\Sym^{|R|}_{\cT}H^1(X)$. When every Hecke
eigenspace $V_\lambda$ has dimension two, restriction to a collision of two
rows gives the rank-two Clebsch--Gordan exact sequence.}

\item[\textbf{Theorem G}] \textbf{(Descent of closings and torsor obstruction,
Theorem~\ref{thm:descent}, Example~\ref{ex:sign},
Propositions~\ref{prop:torsor} and~\ref{prop:vertical}).} \emph{For rank-two
polynomial closings with supplied local references, the groupoid $\cF$ of
closings with chosen comparison witnesses is a stack for the arithmetic fpqc
topology. The full subgroupoid $\cS$ of closings admitting a comparison over
the test is only a prestack, whose stackification $\cL$ consists of closings
admitting comparisons locally. Stackification adds objects already over
$T=\Z_5$ (namely $-P$ for a cut with nonzero trace), and the obstruction is
classified by a torsor under the reference automorphism sheaf $\cA$.}
\end{enumerate}

\subsection{Relation to earlier works in this programme}
This paper builds on and is logically distinct from the author's earlier
preprints in the same programme:
\begin{itemize}
\item \cite{DA26a} computes the maximal central profinite kernel of a two-leg
comparison with a diagonal section and local actions (as a quotient of
$\wedge^2\Pi^{\mathrm{ab}}$), and \cite{DA26b} proves a no-go theorem for
finite descent data on graphs of single-prime or two-prime local blocks.
Part~I proves independent obstructions of a different kind: the $p$-adic vs.\
$\ell$-adic homology signature (Theorem~A), the formal \textup{(Mono)} and
\textup{(Loc)} principles covering prismatization-type stacks, analytic
stacks, ultrapowers, and Connes--Consani sites (Theorem~B), and the continuum
underdetermination and finite-prime invisibility of prime-by-prime Frobenius
data (Theorems~C and~D).
\item \cite{DA26e} glues the $p$-adic Nygaard-filtered prismatizations
$\mathrm{WCart}_p^{\mathcal N}$ along the global Rees stack
$[\A^1/\Gm]_{\Z[1/N]}$ to build a one-leg stack; Theorem~\ref{thm:syn}
explains why morphism legs on any global stack with generic fibre
$[\A^1/\Gm]_\Q$ coincide on generic finite \'etale covers.
\item \cite{DA26c} constructs an arithmetic boundary indexed by partitions of
legs by directly supplying the product structure $R_J$ on marked perfectoid
spaces, and \cite{DA26f} studies matched bundles on that site. \cite{DA26d}
studies first-order coherent two-leg collision topoi $\mathcal G^{\Z}$,
proving full faithfulness of restriction from $\mathcal G^{\Z}$ to
$U_{\mathrm{sep}}^{\Z}$ while leaving $\FLC(U_{\mathrm{sep}})\simeq
\Fin_{\cont}(\Pi^2)$ open. By contrast, Section~\ref{sec:positions} constructs
an $I$-leg ringed position topos $\bY_I$ for arbitrary finite $I$ as a true
iterated $2$-fibre product $\bY_1\times_{\bB}\cdots\times_{\bB}\bY_1$ with
Cartier sections, proves unconditionally that
$\FLC(\bY_I)\simeq\FLC(\bU_I)\simeq\FLC(\bV_I)\simeq\Fin_{\cont}(\Pi^I)$ via
a free integral chart and K\"unneth descent, and constructs commuting partial
transports with the exact $p^k$-Frobenius return law. Sections~\ref{sec:fusion}
and~\ref{sec:closings} (Hecke-incidence fusion and arithmetic fpqc descent of
polynomial closings) have no counterpart in \cite{DA26a,DA26b,DA26c,DA26d,DA26e,DA26f}.
\end{itemize}

\subsection{Reader's guide, dependencies, and scope}\label{sec:scope}
The two parts of this paper are logically independent and may be read in
either order, depending on the reader's interest:
\begin{itemize}
\item \emph{Obstructions to an intrinsic global base:} read
Sections~\ref{sec:axioms}--\ref{sec:bases} (Theorems~A and~B;
Table~\ref{tab:frameworks} summarizes the five closed frameworks).
\item \emph{Prime-by-prime underdetermination and rigidity:} read
Sections~\ref{sec:continuum}--\ref{sec:rigidity} (Theorems~C and~D;
Table~\ref{tab:loci} and Figure~\ref{fig:splane}).
\item \emph{Ringed-topos substitutes, fusion, and descent:} read
Sections~\ref{sec:positions}--\ref{sec:closings} directly; each of these
three sections is self-contained except for notation.
\end{itemize}
Inside Part~I, Theorems~A and~B share only Lemma~\ref{lem:Dv} (used in
Theorem~B and Theorem~\ref{thm:scaling}), and Theorems~C and~D do not use
Theorems~A or~B. The requirements \textup{(S1)--(S6)} are motivational and
enter no proof. Figure~\ref{fig:deps} maps the logical structure of the paper,
and Table~\ref{tab:scope} records the exact status and hypotheses of each main
result.

\begin{figure}[ht]
\centering
\setlength{\unitlength}{1bp}
\begin{picture}(410,148)(0,0)
  \put(0,0){\includegraphics{figures/geom_deps.pdf}}
  \put(102,136){\makebox(0,0){\footnotesize\textsc{Part I: Obstructions (\S\S2--6)}}}
  \put(318,136){\makebox(0,0){\footnotesize\textsc{Part II: Substitutes (\S\S7--9)}}}
  \put(66,106){\makebox(0,0){\footnotesize Lem.~\ref{lem:Dv}}}
  \put(172,106){\makebox(0,0){\footnotesize Thm.~C (\S\ref{sec:continuum})}}
  \put(260,106){\makebox(0,0){\footnotesize Lems.~\ref{inp:free}--\ref{lem:product}}}
  \put(325,106){\makebox(0,0){\footnotesize Prop.~\ref{prop:base}}}
  \put(385,106){\makebox(0,0){\footnotesize Lem.~\ref{lem:witt}}}
  \put(32,54){\makebox(0,0){\footnotesize\textbf{Thm.~A}}}
  \put(32,41){\makebox(0,0){\scriptsize signature (\S\ref{sec:signature})}}
  \put(102,54){\makebox(0,0){\footnotesize\textbf{Thm.~B}}}
  \put(102,41){\makebox(0,0){\scriptsize \textup{(Mono)}/\textup{(Loc)} (\S\ref{sec:bases})}}
  \put(172,54){\makebox(0,0){\footnotesize\textbf{Thm.~D}}}
  \put(172,41){\makebox(0,0){\scriptsize rigidity (\S\ref{sec:rigidity})}}
  \put(260,54){\makebox(0,0){\footnotesize\textbf{Thm.~E}}}
  \put(260,41){\makebox(0,0){\scriptsize $\bY_I$ (\S\ref{sec:positions})}}
  \put(325,54){\makebox(0,0){\footnotesize\textbf{Thm.~F}}}
  \put(325,41){\makebox(0,0){\scriptsize fusion (\S\ref{sec:fusion})}}
  \put(385,54){\makebox(0,0){\footnotesize\textbf{Thm.~G}}}
  \put(385,41){\makebox(0,0){\scriptsize descent (\S\ref{sec:closings})}}
  \put(218,12){\makebox(0,0){\scriptsize\emph{logically independent}}}
\end{picture}
\caption{Logical dependency graph of the main results. No theorem in Part~II depends on Part~I, and the three pillars of Part~II are mutually independent.}\label{fig:deps}
\end{figure}

{\small
\renewcommand{\arraystretch}{1.24}
\begin{longtable}{>{\raggedright}p{0.27\textwidth}>{\raggedright}p{0.15\textwidth}>{\raggedright\arraybackslash}p{0.50\textwidth}}
\toprule
\textbf{Result} & \textbf{Status} & \textbf{Hypotheses and remarks} \\
\midrule
\endhead
\bottomrule
\endfoot
Lem.~\ref{lem:Dv}, Thms.~\ref{thm:signature}, \ref{thm:pieces}
  & Proved & $23\in S$ for Lem.~\ref{lem:Dv}; $p\in S$, $\ell\notin S$, $h_\ell<\infty$ where stated. \\
Thms.~\ref{thm:mono}, \ref{thm:loc}
  & Proved & Formal; morphism legs over $\mathfrak B$. Partial-Frobenius quotients (Rem.~\ref{rem:twisted}) are not covered. \\
Thm.~\ref{thm:syn} (prismatization-type stacks)
  & Proved (generic); conditional (global) & Global coincidence needs $\pi_1$-density of the generic fibre, unverified for prismatic stacks. \\
Thms.~\ref{thm:analytic}, \ref{thm:ultra}, \ref{thm:scaling}
  & Proved & Two analytic regimes; non-principal ultrafilter; topos-theoretic $\FEt$ for Connes--Consani sites. \\
Thms.~\ref{thm:continuum}, \ref{thm:WR}; Props.~\ref{prop:companion}, \ref{prop:connections}, \ref{prop:nodal}
  & Proved & Local Frobenius data; chart-blindness (Rem.~\ref{rem:blind}) is conditional on Hyp.~\ref{hyp:T}. \\
Thm.~\ref{thm:perturb}, Cor.~\ref{cor:invisible}, Prop.~\ref{prop:semilocal}, Thms.~\ref{thm:comparison}, \ref{thm:autlocus}
  & Proved & Strong multiplicity one \cite{JS}, Chebotarev, Faltings \cite{Fal,DR}, Harish-Chandra \cite{HC,BJ}, \cite{HLTT} ($\ell\in S$). \\
Props.~\ref{prop:power}, \ref{prop:repetition}; Lemmas~\ref{inp:free}, \ref{lem:product}; Thms.~\ref{thm:fin}, \ref{thm:transport}; Prop.~\ref{prop:limits}
  & Proved & Marked local rings and residue law are supplied (Rem.~\ref{rem:supplied}). \\
Thms.~\ref{thm:incidence}, \ref{thm:fusion}; Prop.~\ref{prop:bound}
  & Proved & Characteristic zero, hypotheses \textup{(H0)--(H1)}. Diagonal Galois action only; no partial Frobenii. \\
Thm.~\ref{thm:descent}; Ex.~\ref{ex:sign}; Props.~\ref{prop:torsor}, \ref{prop:vertical}
  & Proved & Rank-two, one-block closings with cut comparison and optional line condition; reference data supplied. \\
\caption{Scope and assumptions of the main results.}\label{tab:scope}
\end{longtable}}

\subsection{Notation and conventions}
Throughout (except in Section~\ref{sec:fusion}, where $S$ temporarily denotes
$\Sym^n X$, and Proposition~\ref{prop:vertical}, where $S$ denotes a perfect
$\F_p$-algebra), $S$ is a finite set of places of $\Q$ containing $\infty$,
$R=\Z[1/S]$ is the ring obtained by inverting the finite primes in $S$, $\cP$
is the set of rational primes outside $S$, $\Q_S$ is the maximal extension of
$\Q$ unramified outside $S$, and $\Pi=\Gal(\Q_S/\Q)=\pi_1^{\et}(\Spec R)$. For
a finite Galois $F/\Q$ inside $\Q_S$ put $\Pi_F=\Gal(\Q_S/F)$, and let
$r_2(F)$ be its number of complex places. For a place $v$ of $\Q$,
$D_v\subset\Pi$ is a decomposition group (defined up to conjugacy). For a
profinite group $H$ and a prime $q$,
$H_1(H,\Q_q):=\Hom_{\cont}(H,\Q_q)^\vee$.

All rings are commutative with unit. For a scheme, stack, or analytic ring
$Y$, $\FEt(Y)$ is its category of finite \'etale covers; when $Y$ is connected
with a fibre functor this is a Galois category with group $\pi_1(Y)$
\cite[Exp.~V]{SGA1}. For a topos $E$, $\FLC(E)$ (also written $\FEt(E)$ in
Part~I when treating schemes, stacks, and topoi uniformly) is its category of
finite locally constant objects. $\Fin_{\cont}(G)$ is the category of finite
sets with a continuous action of a profinite group $G$.

\partbanner{Part I}{Obstructions to an intrinsic two-leg base\\and underdetermination}{Independence axioms \textup{(S1)--(S9)}, the $p$-adic versus $\ell$-adic homology signature, closure of five global frameworks under \textup{(Mono)} and \textup{(Loc)}, and the continuum underdetermination and finite-prime invisibility of prime-by-prime Frobenius data.}

%======================================================================
\section{The independence requirements}\label{sec:axioms}
%======================================================================

\subsection{Two-leg data}

\begin{definition}\label{def:datum}
A \emph{two-leg datum for $\Spec R$} consists of:
\begin{enumerate}
\item an ambient category $\mathcal C$ with fibre products, and a
contravariant functor $Y\mapsto\FEt(Y)$ to categories, such that
$\FEt(Y)$ is a Galois category for connected $Y$ (with a chosen fibre
functor, giving $\pi_1(Y)$);
\item an \emph{absolute base} $\mathfrak B\in\mathcal C$ and an
\emph{incarnation} of $\Spec R$: an object $B$ with a morphism
$B\to\mathfrak B$ and an isomorphism $c:\pi_1(B)\xrightarrow{\sim}\Pi$;
\item a \emph{two-leg space} $Y$ with morphisms $g_1,g_2:Y\to B$ over
$\mathfrak B$ (\emph{morphism legs}). The universal case is
$Y=B\times_{\mathfrak B}B$ with the projections.
\end{enumerate}
The \emph{legs} are the homomorphisms
$\mathrm{leg}_i:=c\circ(g_i)_*:\pi_1(Y)\to\Pi$, $i=1,2$, defined up to
conjugation.
\end{definition}

\begin{remark}[twisted legs]\label{rem:twisted}
The function-field model does not fit Definition~\ref{def:datum}. Take
$\mathcal C$ to be stacks over $\F_q$, $\mathfrak B=\Spec\F_q$, $B=X$
and write $Y=(X\times_{\F_q}X)/\Phi_1^\Z$ as shorthand for descent
along the partial Frobenius on finite \'etale covers (equivalently,
use the automorphism on the perfection). The second projection descends to
a morphism $Y\to X$, but the first does not, since
$\mathrm{pr}_1\circ\Phi_1=\Frob_X\circ\mathrm{pr}_1$, where $\Frob_X$ is
the ($\F_q$-linear) $q$-power Frobenius of $X$. The first leg exists
only because $\Frob_X^*$ is isomorphic to the identity on $\FEt(X)$. For
$Z\to X$ finite \'etale, the relative Frobenius
$Z\to X\times_{\Frob_X,X}Z$ is a morphism of \'etale $X$-schemes, hence
\'etale. It is also radicial, so it is an open immersion
\cite[Thm.~17.9.1]{EGA}, and it is surjective, so it is an isomorphism. With this descent datum along $\Phi_1$,
$\mathrm{pr}_1^*$ becomes a functor $\FEt(X)\to\FEt(Y)$:
\[
\begin{array}{ccc}
X\times_{\F_q} X & \xrightarrow{\;\;\Phi_1 = \Frob_X\times\mathrm{id}\;\;} & X\times_{\F_q} X \\[4pt]
\Big\downarrow\scriptstyle\mathrm{pr}_1 & & \Big\downarrow\scriptstyle\mathrm{pr}_1 \\[6pt]
X & \xrightarrow{\;\;\;\;\;\Frob_X\;\;\;\;\;} & X
\end{array}
\qquad\Longrightarrow\qquad
\FEt(X) \xrightarrow[\;\Frob_X^*\cong\mathrm{id}\;]{\;\mathrm{pr}_1^*\;} \FEt(X\times_{\F_q}X)^{\Phi_1}.
\]
We call a leg
obtained in this way a \emph{twisted leg}. It is given by a morphism
from a cover $\widetilde Y\to Y$ to $B$ that intertwines the deck
transformations with endomorphisms $\varphi$ of $B$ satisfying
$\varphi^*\cong\mathrm{id}$ on $\FEt(B)$. Drinfeld's lemma says that
$(\mathrm{leg}_1,\mathrm{leg}_2)$ is an isomorphism onto $\pi_1(X)^2$,
with $\mathrm{leg}_1$ twisted. So the function-field model satisfies the
condition (D) below only through a twisted leg. Definition~\ref{def:datum}
and (S8$_{\mathrm{mor}}$) admit only morphism legs. The results of
Section~\ref{sec:bases} therefore concern exactly the case that
Drinfeld's lemma escapes, and they say nothing about partial-Frobenius
quotients.
\end{remark}

The following group-theoretic condition is what survives of Drinfeld's
lemma.

\begin{definition}\label{def:D}
Let $G$ be a profinite group with continuous homomorphisms
$\mathrm{leg}_1,\mathrm{leg}_2:G\to\Pi$. Put $N_i=\ker(\mathrm{leg}_i)$.
We say $G$ satisfies \emph{condition~(D)} if
\begin{enumerate}
\item[(D1)] $(\mathrm{leg}_1,\mathrm{leg}_2):G\to\Pi\times\Pi$ is
surjective, and
\item[(D2)] $[N_1,N_2]=1$.
\end{enumerate}
\end{definition}

For $G=\Pi\times\Pi$ with the projections, $N_1=1\times\Pi$ and
$N_2=\Pi\times1$, so (D) holds. This tautological example is the reason
for requirement (S8).

\subsection{The requirements (S1)--(S9)}
A candidate base must provide a two-leg datum satisfying the following.
Requirements (S1)--(S6) are motivation only and are used in no theorem.
Requirements (S2), (S3), (S5) and (S9) are stated informally. The
theorems use only the precise forms (S7), (S8$_{\mathrm{mor}}$),
(S8$_{\mathrm{grp}}$) and condition (D).

\begin{enumerate}
\item[(S1)] \textbf{Mixed legs.} A single test object carries a leg at
$p$ and a leg at $\ell$ for some primes $p\ne\ell$. In ring-based
frameworks this forbids encoding the prime of a leg by a residue
characteristic: if a ring $A\neq0$ had both $p$ and $\ell$ in its
Jacobson radical, then $1=up+v\ell$ would lie in it.
\item[(S2)] \textbf{Moving legs.} Legs at each prime vary in families
with positive-dimensional parameter spaces; they are not only discrete
data such as torsion points or kernels of isogenies of fixed degree.
\item[(S3)] \textbf{Prime-specific positions.} The prime of a leg is a
function of its position: the spaces of legs at distinct primes are not
identified with one another.
\item[(S4)] \textbf{Closed collisions.} The locus where the two legs
coincide is closed in the parameter space of pairs of legs.
\item[(S5)] \textbf{Intrinsic collisions.} The collision locus does
not depend on auxiliary choices (coordinates, presentations).
\item[(S6)] \textbf{Cartier legs.} Each leg is an effective Cartier
divisor on a relative curve over the test object, so that modifications
of vector bundles or $G$-torsors along legs are defined and do not
extend automatically across the leg.
\item[(S7)] \textbf{Non-abelian monodromy.} Each leg
$\mathrm{leg}_i:\pi_1(Y)\to\Pi$ is surjective. If $23\in S$ then $\Pi$
has a quotient $S_3$ (Lemma~\ref{lem:Dv}), so an abelian $\pi_1(Y)$
fails (S7).
\item[(S8)] \textbf{Relations produced, not imported.} The relations
of $\Pi$ between different primes must come from the geometry of the
datum, not be supplied as $\Pi$ itself, as a given Galois
representation, or as Galois labels. We use two precise forms:
\begin{enumerate}
\item[(S8$_{\mathrm{mor}}$)] the legs are induced by \emph{morphisms}
$g_1,g_2:Y\to B$ in $\mathcal C$ to an incarnation $B$ of $\Spec R$ (as
in Definition~\ref{def:datum}), and (D1) holds for $\pi_1(Y)$. This
excludes twisted legs (Remark~\ref{rem:twisted}), so it is stronger
than what Drinfeld's lemma supplies in the function-field model;
\item[(S8$_{\mathrm{grp}}$)] relative to a class of ``pieces'', the
non-geometric part of the leg-one kernel has $\ell$-independent first
homology (Definition~\ref{def:betti}).
\end{enumerate}
\item[(S9)] \textbf{Partial Frobenius.} For each prime $q\notin S$
there is an operation on the two-leg space (an endomorphism or a
correspondence) that fixes the second leg and acts on the first leg as
$\Frob_q$, such that the arithmetic action on the fibre is central in
the group these operations generate. (Informal. Quotients by such
operations generally have twisted legs, Remark~\ref{rem:twisted}.)
\end{enumerate}

\begin{remark}\label{rem:failure-modes}
Two failure modes recur below. \textbf{(Mono)}: the legs coincide,
$\mathrm{leg}_1=\mathrm{leg}_2$ up to conjugation; then the image of
$(\mathrm{leg}_1,\mathrm{leg}_2)$ is contained in a conjugate of the
diagonal, so (D1) fails as soon as $\Pi\ne1$. \textbf{(Loc)}: the legs
factor through a decomposition group $D_v$; then (D1) fails as soon as
$D_v\ne\Pi$.
\end{remark}

\begin{lemma}\label{lem:Dv}
Assume $23\in S$. Then $\Pi$ has a quotient $\Gal(H/\Q)\cong S_3$, and
for every place $v$ of $\Q$ the image of $D_v$ in $S_3$ is a proper
subgroup. In particular $\Pi$ is not abelian and $D_v\ne\Pi$ for every
place $v$.
\end{lemma}

\begin{proof}
Let $K=\Q(\sqrt{-23})$; its class number is $3$. Let $H$ be its Hilbert
class field, the splitting field of $x^3-x-1$ (discriminant $-23$).
Then $H/\Q$ is Galois with group $S_3$ and is unramified outside
$\{23,\infty\}$, so $H\subset\Q_S$. For $v=\infty$ the image of $D_v$
has order at most $2$. For a finite $q\ne23$, $H/\Q$ is unramified at
$q$, so the image of $D_q$ is cyclic, hence proper in $S_3$. For $v=23$:
the prime $\mathfrak p=(\sqrt{-23})$ of $K$ above $23$ is principal,
hence splits completely in $H/K$, so the decomposition group at $23$ in
$\Gal(H/\Q)$ has order $e f=2\cdot1=2$.
\end{proof}

%======================================================================
\section{The arithmetic signature of a two-leg group}\label{sec:signature}
%======================================================================
\secguide{Overview. Any profinite group $G\to\Pi\times\Pi$ satisfying the Drinfeld shadow~\textup{(D)} carries an asymmetric homology signature: along cyclotomic towers for $p\in S$, its $p$-adic first homology grows at least as $r_2(F)+1$, whereas its $\ell$-adic homology ($\ell\notin S$) stays bounded by $h_\ell$. Theorem~\ref{thm:pieces} forces this unbounded excess into the non-geometric quotient $\Delta^F$ whenever pieces carry no invariant $p$-adic functionals.}

Throughout this section $G$ satisfies (D), $p\in S$ is a finite prime,
and $\ell\notin S$ is a prime. For finite Galois $F\subset\Q_S$ put
\begin{gather*}
G_F=\mathrm{leg}_2^{-1}(\Pi_F),\qquad
\widetilde U_F=N_1\cap G_F,\qquad Z_0=N_1\cap N_2,\\
h_\ell=\dim H_1(N_1,\Q_\ell)\in\N\cup\{\infty\}.
\end{gather*}

\begin{lemma}\label{lem:CFT}
Let $F\subset\Q_S$ be finite Galois over $\Q$.
\begin{enumerate}
\item $\Hom_{\cont}(\Pi_F,\Q_\ell)=0$.
\item $\dim_{\Q_p}\Hom_{\cont}(\Pi_F,\Q_p)\ge r_2(F)+1$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) A nonzero continuous homomorphism $\Pi_F\to\Q_\ell$ has image a
compact subgroup $\cong\Z_\ell$, hence defines a $\Z_\ell$-extension of
$F$ inside $\Q_S$. A $\Z_\ell$-extension is unramified at every place
not above $\ell$, including the archimedean ones \cite[Prop.~13.2]{Was}.
Since $\ell\notin S$, it is unramified everywhere, contradicting the
finiteness of the class group of $F$.
(2) By \cite[Thm.~13.4]{Was}, $F$ has $r_2(F)+1+\delta$ independent
$\Z_p$-extensions with $\delta\ge0$. They are unramified outside $p$
\cite[Prop.~13.2]{Was}, hence contained in $\Q_S$ because $p\in S$.
\end{proof}

\begin{theorem}[arithmetic signature]\label{thm:signature}
Let $G$ satisfy (D). Then:
\begin{enumerate}
\item $G=N_1N_2$, $Z_0$ is central in $G$, and $\mathrm{leg}_2$
induces $N_1/Z_0\cong\Pi$; thus $N_1$ is a central extension of $\Pi$.
\item For every $F$, $\dim H_1(\widetilde U_F,\Q_\ell)\le h_\ell$.
\item For every $F$, $\dim H_1(\widetilde U_F,\Q_p)\ge r_2(F)+1$.
\end{enumerate}
In particular, if $h_\ell<\infty$, the excess
$\dim H_1(\widetilde U_F,\Q_p)-\dim H_1(\widetilde U_F,\Q_\ell)\ge
r_2(F)+1-h_\ell$ is unbounded along $F=\Q(\zeta_{p^k})$, $k\to\infty$.
\end{theorem}

\begin{proof}
(1) Given $g\in G$, (D1) gives $n\in G$ with
$(\mathrm{leg}_1(n),\mathrm{leg}_2(n))=(\mathrm{leg}_1(g),1)$; then
$n\in N_2$ and $gn^{-1}\in N_1$. So $G=N_1N_2$. By (D2), $Z_0$
commutes with $N_1$ and $N_2$, hence is central. By (D1),
$\mathrm{leg}_2|_{N_1}$ is onto $\Pi$, with kernel $Z_0$.

(2) By (1), $Z_0\subset\widetilde U_F$ and
$1\to Z_0\to\widetilde U_F\to\Pi_F\to1$ is exact. By
Lemma~\ref{lem:CFT}(1), restriction
$\Hom_{\cont}(\widetilde U_F,\Q_\ell)\to\Hom_{\cont}(Z_0,\Q_\ell)$ is
injective. The subgroup $\widetilde U_F$ is open of index $n=[F:\Q]$ in
$N_1$; let $V:N_1^{\mathrm{ab}}\to\widetilde U_F^{\mathrm{ab}}$ be the
(continuous) transfer. For central $z\in Z_0$, $z$ fixes every coset
$r\widetilde U_F$, so $V(z)=\prod_r r^{-1}zr=z^n$. Hence
$\varphi\mapsto\varphi\circ V$ maps $\Hom_{\cont}(\widetilde U_F,\Q_\ell)$
to $\Hom_{\cont}(N_1,\Q_\ell)$ with
$(\varphi\circ V)|_{Z_0}=n\,\varphi|_{Z_0}$, so it is injective. Thus
$\dim H_1(\widetilde U_F,\Q_\ell)\le h_\ell$.

(3) By (1), $\mathrm{leg}_2$ maps $\widetilde U_F$ onto $\Pi_F$. Hence
\[
\Hom_{\cont}(\Pi_F,\Q_p)\hookrightarrow\Hom_{\cont}(\widetilde U_F,\Q_p),
\]
and we apply Lemma~\ref{lem:CFT}(2). The fields
$\Q(\zeta_{p^k})$ lie in $\Q_S$ and $r_2(\Q(\zeta_{p^k}))\to\infty$.
\end{proof}

\begin{remark}
Let $Y$ be a smooth, affine, geometrically connected curve over $\F_q$
of characteristic $p$, and let $G=\pi_1(Y)\times\pi_1(Y)$ with the
projections, as in Drinfeld's lemma. Then $N_1=1\times\pi_1(Y)$ is the
\emph{arithmetic} fundamental group of $Y$. For $\ell\ne p$, the
Hochschild--Serre sequence gives
\[
0\to H^1(\F_q,\Q_\ell)\to\Hom_{\cont}(\pi_1(Y),\Q_\ell)\to
H^1(Y_{\bar\F_q},\Q_\ell)^{\Frob}.
\]
The last space is finite-dimensional because \'etale cohomology of
$Y_{\bar\F_q}$ is finite-dimensional. It is zero because the eigenvalues
of Frobenius on $H^1(Y_{\bar\F_q},\Q_\ell)$ have absolute value $q^{1/2}$
or $q$ (Weil), so none equals $1$. Hence $h_\ell=1$. On the other hand,
Artin--Schreier--Witt theory (Witt-vector extensions of the coordinate
ring) gives infinitely many independent $\Z_p$-extensions of $Y$ itself,
so the $p$-adic first homology of $N_1$ is infinite-dimensional. This is
the same signature. Here both parts are carried by the arithmetic group
$\pi_1(Y)$. The next definition and theorem say where the signature must
sit in mixed characteristic.
\end{remark}

\begin{definition}\label{def:betti}
A \emph{system of pieces} for $G$ assigns to each $F$ a family
$\mathcal P_F$ of pairs $(I,D_I)$ of closed subgroups $I\subset\widetilde
U_F$ and $D_I\subset G_F$ with $D_I$ normalizing $I$. (In applications
$I$ is the image of the geometric fundamental group of a piece $P$
mapping to the two-leg space and $D_I$ the image of its arithmetic
fundamental group.) Let $L_F\subset\widetilde U_F$ be the closed normal
subgroup generated by all $I\in\mathcal P_F$ and
$\Delta^F:=\widetilde U_F/L_F$, the \emph{non-geometric part}. We say
$G$ is \emph{Betti-type at $\ell$} if
$\dim H_1(\Delta^F,\Q_p)=\dim H_1(\Delta^F,\Q_\ell)$ for every $F$.
This is (S8$_{\mathrm{grp}}$).
\end{definition}

\begin{lemma}\label{lem:invariance}
Every $\varphi\in\Hom_{\cont}(\widetilde U_F,\Q_p)$ satisfies
$\varphi(gxg^{-1})=\varphi(x)$ for all $g\in G_F$ and
$x\in\widetilde U_F$.
\end{lemma}

\begin{proof}
$\widetilde U_F$ is normal in $G_F$. Given $g\in G_F$, by
Theorem~\ref{thm:signature}(1) choose $u\in N_1$ with
$\mathrm{leg}_2(u)=\mathrm{leg}_2(g)\in\Pi_F$; then $u\in\widetilde U_F$
and $n=u^{-1}g\in N_2$. Conjugation by $n$ is trivial on
$\widetilde U_F\subset N_1$ by (D2), and conjugation by $u$ is trivial on
$\widetilde U_F^{\mathrm{ab}}$.
\end{proof}

\begin{theorem}[pieces without invariant functionals]\label{thm:pieces}
Let $G$ satisfy (D) with $h_\ell<\infty$, and fix a system of pieces.
Suppose that for every $F$ in a family with $r_2(F)\to\infty$ and every
$(I,D_I)\in\mathcal P_F$,
\[
\Hom_{\cont}(I,\Q_p)^{D_I}=0
\]
($D_I$ acting by conjugation). This holds in particular if
$\Hom_{\cont}(I,\Q_p)=0$, or if $\Hom_{\cont}(I,\Q_p)$ is
finite-dimensional and some element of $D_I$ acts on it without
eigenvalue $1$. Then for those $F$,
\[
r_2(F)+1\le\dim H_1(\Delta^F,\Q_p),\qquad
\dim H_1(\Delta^F,\Q_\ell)\le h_\ell,
\]
so $G$ is not Betti-type at $\ell$, i.e.\ (S8$_{\mathrm{grp}}$) fails
for the given $\ell$.
\end{theorem}

\begin{proof}
From $1\to L_F\to\widetilde U_F\to\Delta^F\to1$,
$\Hom_{\cont}(\Delta^F,\Q_p)\to\Hom_{\cont}(\widetilde U_F,\Q_p)$ is
injective with image the homomorphisms vanishing on $L_F$. Let
$\varphi\in\Hom_{\cont}(\widetilde U_F,\Q_p)$ and
$(I,D_I)\in\mathcal P_F$. By Lemma~\ref{lem:invariance},
$\varphi|_I$ is $D_I$-invariant, hence $0$. As $\varphi$ is
conjugation-invariant, it vanishes on all conjugates of every $I$, hence
on the dense subgroup they generate, hence on $L_F$ by continuity. So
$H_1(\widetilde U_F,\Q_p)\cong H_1(\Delta^F,\Q_p)$, and
Theorem~\ref{thm:signature}(3) gives the first inequality. The second
follows from $\Hom_{\cont}(\Delta^F,\Q_\ell)\hookrightarrow
\Hom_{\cont}(\widetilde U_F,\Q_\ell)$ and
Theorem~\ref{thm:signature}(2).
\end{proof}

The proof of Theorems~\ref{thm:signature} and~\ref{thm:pieces} is summarized by
the homology ladder
\[
\begin{array}{ccccccccc}
1 & \longrightarrow & Z_0 & \longrightarrow & \widetilde U_F & \longrightarrow & \Pi_F & \longrightarrow & 1 \\[4pt]
& & & & \Big\downarrow\scriptstyle\text{quotient by }L_F & & & & \\[6pt]
& & & & \Delta^F & & & &
\end{array}
\]
which splits asymmetrically on $\Q_p$- versus $\Q_\ell$-coefficients:
\begin{align*}
\Hom_{\cont}(\Pi_F,\Q_p) &\;\hookrightarrow\; \Hom_{\cont}(\widetilde U_F,\Q_p)
  \;\xleftarrow{\;\sim\;}\; \Hom_{\cont}(\Delta^F,\Q_p)
  &&\bigl(\dim \ge r_2(F)+1 \to \infty\bigr), \\[4pt]
\Hom_{\cont}(\Delta^F,\Q_\ell) &\;\hookrightarrow\; \Hom_{\cont}(\widetilde U_F,\Q_\ell)
  \;\xhookrightarrow{\;\circ V\;}\; \Hom_{\cont}(N_1,\Q_\ell)
  &&\bigl(\dim \le h_\ell < \infty\bigr).
\end{align*}

\begin{remark}
Theorem~\ref{thm:pieces} uses no smoothness, finiteness or
compactification hypothesis on the pieces. What it leaves open are
pieces whose $p$-adic homology has nonzero invariant classes (for
instance $p$-adically wild pieces, or weight-zero classes), and groups
with $h_\ell=\infty$ for every $\ell\notin S$.
\end{remark}

%======================================================================
\section{Global bases: coinciding legs and local legs}\label{sec:bases}
%======================================================================
\secguide{Overview. Two elementary categorical principles---factoring through a subterminal object~\textup{(Mono)} and factoring through a local completion~\textup{(Loc)}---close five natural global frameworks for morphism legs, while explaining precisely how Drinfeld's twisted leg escapes. Table~\ref{tab:frameworks} summarizes the outcomes.}

\subsection{Two formal principles}

The two collapse mechanisms of this section are summarized by the diagrams
\[
\text{\textup{(Mono)}:\quad}
Y \underset{g_2}{\overset{g_1}{\rightrightarrows}} B
\xrightarrow[\;\sim\;\text{on }\FEt\;]{\;\pi\;} E
\;\hookrightarrow\; \mathfrak B
\qquad\qquad
\text{\textup{(Loc)}:\quad}
Y \underset{g_2}{\overset{g_1}{\rightrightarrows}} B
\xrightarrow[\;\sim\;\text{on }\FEt\;]{\;\pi_v\;} \Spec O_v
\longrightarrow \Spec R.
\]

\begin{theorem}[(Mono)]\label{thm:mono}
Let $\mathcal C$ be as in Definition~\ref{def:datum}. Suppose the
structure morphism $B\to\mathfrak B$ factors as $B\xrightarrow{\pi}
E\to\mathfrak B$ in $\mathcal C$, where $E\to\mathfrak B$ is a
monomorphism and
$\pi^*:\FEt(E)\to\FEt(B)$ is an equivalence. Then for any
$g_1,g_2:Y\to B$ over $\mathfrak B$ there is a natural isomorphism
$g_1^*\cong g_2^*$ of functors $\FEt(B)\to\FEt(Y)$, and hence
$(g_1)_*=(g_2)_*$ on $\pi_1$ up to conjugation.
\end{theorem}

\begin{proof}
The composites $Y\to B\to E\to\mathfrak B$ agree, so $\pi g_1=\pi g_2$
since $E\to\mathfrak B$ is a monomorphism. Fix a quasi-inverse
$\kappa$ of $\pi^*$ with $\pi^*\kappa\cong\mathrm{id}$. Then
$g_1^*\cong g_1^*\pi^*\kappa=(\pi g_1)^*\kappa=(\pi g_2)^*\kappa\cong
g_2^*$.
\end{proof}

\begin{remark}
In Theorem~\ref{thm:mono} the incarnation $B$ need not itself be
subterminal; only its finite \'etale theory has to be pulled back from
a subterminal object. The typical case is $E=\Spec R$ and
$\mathfrak B=\Spec\Z$ (or $\Spec\Q\to\Spec\Z$): localizations are
monomorphisms.
\end{remark}

\begin{lemma}[density]\label{lem:dense}
Let $j:U\to Y$ be a morphism of connected objects with
$j_*:\pi_1(U)\to\pi_1(Y)$ surjective (equivalently, $j^*$ fully
faithful on $\FEt$ \cite[Exp.~V, Prop.~6.9]{SGA1}). If
$g_1j$ and $g_2j$ induce conjugate maps on $\pi_1$, so do $g_1$ and
$g_2$.
\end{lemma}

\begin{proof}
$(g_i)_*\circ j_*=(g_ij)_*$, and $j_*$ is surjective.
\end{proof}

\begin{theorem}[(Loc)]\label{thm:loc}
Let $v$ be a place of $\Q$ and $O_v\in\{\Q_v,\Z_v\}$ (with
$\Z_\infty:=\R$, and $\Z_v$ allowed only for $v\notin S$). Suppose the
local object $B$ admits a morphism $\pi_v:B\to\Spec O_v$ in $\mathcal C$
such that $\pi_v^*$ is an equivalence on $\FEt$. Here allow the comparison
$c$ to be just a homomorphism, the composite of $(\pi_v)_*$ with the map
$\pi_1(\Spec O_v)\to\Pi$ induced by $\Spec O_v\to\Spec R$.
Then each leg has image in $D_v$, and if $23\in S$ the pair
$(\mathrm{leg}_1,\mathrm{leg}_2)$ is not surjective onto $\Pi\times\Pi$.
\end{theorem}

\begin{proof}
The image of $\pi_1(\Spec O_v)\to\Pi$ is $D_v$: for $O_v=\Q_v$ this is
the decomposition map, and for $O_v=\Z_v$ the map
$\Gal(\bar\Q_v/\Q_v)\to\pi_1(\Spec\Z_v)$ is surjective with composite the
decomposition map. So $\mathrm{leg}_i=c\circ(g_i)_*$ lands in
$D_v$; apply Lemma~\ref{lem:Dv}.
\end{proof}

\begin{remark}\label{rem:gluing}
Gluing incarnations at several places along a common generic piece
produces, if a van Kampen theorem holds, a group generated by the
decomposition groups $D_v$. By Chebotarev these generate $\Pi$
topologically, but the gluing imposes only the relations coming from
the overlaps; the remaining relations of $\Pi$ must then be supplied
by hand, against (S8). We do not prove a statement of this kind here
and record it as expected. For instance, let an analytic stack (in the
sense of Section~\ref{subsec:analytic}) be covered by charts $\Spec A_v$
with underlying rings $A_v(*)=O_v$ as in Theorem~\ref{thm:loc} and
$\FEt(\Spec A_v)\simeq\FEt(\Spec O_v)$ compatibly with $c$. Then
Theorem~\ref{thm:loc} applies chart by chart, and each chart has legs
in $D_v$. Passing from the charts to the glued stack would require
descent of $\FEt$ for the analytic topology, which is not shown here.
\end{remark}

\subsection{Stacks over $\Z$ and prismatization-type stacks}

\begin{corollary}\label{cor:stacks}
Let $\mathcal C$ be any category of stacks (or fibred categories) over
the category of schemes, $\mathfrak B=\Spec\Z$, and $B=\Spec R$. Then
the legs coincide.
\end{corollary}

\begin{proof}
$\Spec R\to\Spec\Z$ is an open immersion, hence a monomorphism; apply
Theorem~\ref{thm:mono} with $E=B$.
\end{proof}

\begin{lemma}\label{lem:gerbe}
Let $Y$ be a scheme and $H\to Y$ a smooth group scheme with connected
fibres. Then $\rho^*:\FEt(Y)\to\FEt(BH)$, for the structure map
$\rho:BH\to Y$, is an equivalence.
\end{lemma}

\begin{proof}
A finite \'etale cover of $BH$ is a finite \'etale $Z\to Y$ with an
action of $H$ over $Y$, that is, a homomorphism
$\alpha:H\to\underline{\Aut}_Y(Z)$. As $Z/Y$ is finite \'etale, so is
$\underline{\Aut}_Y(Z)$, and its identity section is open and closed.
So $\ker\alpha\subset H$ is an open and closed subscheme containing the
identity section. Each fibre $H_y$ is connected, so $\ker\alpha$
contains every point of $H$, hence equals $H$. Thus every action is
trivial, and morphisms between trivial $H$-objects are automatically
equivariant; so $\rho^*$ is fully faithful and essentially surjective.
\end{proof}

\begin{theorem}[prismatization-type stacks]\label{thm:syn}
Let $\mathcal B$ be a stack over $\Spec\Z$ whose generic fibre
$\mathcal B_\Q$ has $\FEt(\Spec\Q)\xrightarrow{\sim}\FEt(\mathcal B_\Q)$ by
pullback. This holds for $\mathcal B_\Q=\Spec\Q$, for
$\mathcal B_\Q=B\mathbf G_{m,\Q}$, and for $\mathcal B_\Q=[\A^1/\Gm]_\Q$.
\begin{enumerate}
\item For every stack $\mathcal Y$ over $\Spec\Z$ and $g_1,g_2:\mathcal
Y\to\mathcal B$ over $\Spec\Z$, the restrictions $g_{1,\Q},g_{2,\Q}$
induce isomorphic functors $\FEt(\mathcal B_\Q)\to\FEt(\mathcal Y_\Q)$.
\item If moreover $\pi_1(\mathcal Y_\Q)\to\pi_1(\mathcal Y)$ is
surjective (the generic fibre is $\pi_1$-dense), then $g_1,g_2$ induce
conjugate maps $\pi_1(\mathcal Y)\to\pi_1(\mathcal B)$.
\end{enumerate}
\end{theorem}

\begin{proof}
The three examples: for $\Spec\Q$ there is nothing to prove; for
$B\mathbf G_{m,\Q}$ apply Lemma~\ref{lem:gerbe}. For $[\A^1/\Gm]_\Q$, the
$\Gm$-torsor $\A^1_\Q\to[\A^1/\Gm]_\Q$ has connected fibres, so it
pulls connected finite \'etale covers back to connected ones and
$\pi_1(\A^1_\Q)\to\pi_1([\A^1/\Gm]_\Q)$ is surjective
\cite[Exp.~V, Prop.~6.9]{SGA1}; the composite to $\pi_1(\Spec\Q)$ is an
isomorphism because $\A^1_{\bar\Q}$ is simply connected; hence both maps
are isomorphisms.
(1) Apply Theorem~\ref{thm:mono} with $B=\mathcal B_\Q$, $E=\Spec\Q$,
$\mathfrak B=\Spec\Z$, using that $\Spec\Q\to\Spec\Z$ is a monomorphism.
(2) Let $j:\mathcal Y_\Q\to\mathcal Y$ and
$j_{\mathcal B}:\mathcal B_\Q\to\mathcal B$ be the inclusions, so that
$g_ij=j_{\mathcal B}g_{i,\Q}$. By (1), $(g_{1,\Q})_*$ and
$(g_{2,\Q})_*$ are conjugate, so $(g_1j)_*=(j_{\mathcal
B})_*(g_{1,\Q})_*$ and $(g_2j)_*$ are conjugate. Apply
Lemma~\ref{lem:dense} to $j$. No hypothesis on
$\FEt(\mathcal B)\to\FEt(\mathcal B_\Q)$ is needed. Such a hypothesis
could not hold in the cases of interest anyway, since it would force
$\pi_1(\mathcal B)\cong\Gal(\bar\Q/\Q)$.
\end{proof}

\begin{remark}
Theorem~\ref{thm:syn} applies to any global stack glued from the
$p$-adic Cartier--Witt or syntomic stacks of Bhatt--Lurie and Drinfeld
\cite{BL,Dri} along a generic de Rham or Hodge stack of one of the
three listed forms. The $\Gm$-gerbe that makes such a generic fibre
non-subterminal is invisible to finite \'etale covers. At a single prime
the Cartier--Witt stack is not subterminal over $\Spf\Z_p$; evaluated on
perfectoid test objects it recovers untilts through the equivalence of
perfect prisms with perfectoid rings \cite[Thm.~3.10]{BS}. This
does not establish an equivalence on finite \'etale covers.
The density hypothesis in (2) has not been verified for prismatic stacks,
so global failure for glued prismatic stacks is conditional on it.
\end{remark}

\subsection{Analytic stacks}\label{subsec:analytic}
We use the analytic rings of Clausen--Scholze \cite{CS}. For an analytic
ring $A$ write $A(*)$ for its underlying ring, and define
$\FEt(\Spec A)$ as the category of $A$-algebras whose underlying
condensed ring is finite \'etale over that of $A$, with the induced
analytic structure. This is the only notion of finite \'etale cover
used here; finer notions are not covered.

\begin{theorem}[analytic stacks]\label{thm:analytic}
Let $\mathcal B$ be an analytic stack over $\Z$ with a comparison
$c:\pi_1(\mathcal B)\cong\Pi$.
\begin{enumerate}
\item If $\mathcal B$ is covered by affine $\Spec A_i$ with
$A_i(*)\in\{R,\Q\}$, the unique maps $\Spec A_i\to\Spec R$ (with $R$
carrying the structure induced from $\Z$) glue to $\pi:\mathcal
B\to\Spec R$ over $\Spec\Z$. If $c$ is induced by $\pi$ and $\pi^*$ is an
equivalence on $\FEt$, the legs of any two-leg space over $\Z$ coincide.
\item Let $\mathcal B=[\Spec A/\Gamma]$ with $A\otimes_\Z A\cong A$ (for
example $A$ with discrete underlying condensed ring $R$ or $\Q$) and
$\Gamma$ a group object acting over $\Spec\Z$. Then the action is
trivial, $\mathcal B=B\Gamma\times\Spec A$, and $\pi_1(\mathcal B)\cong
K\rtimes\pi_1(\Spec A)$ with $K=\ker(\pi_*)$, split by the unit section.
The two legs agree after projection to $\pi_1(\Spec A)$. If $K=1$ (for
instance if every homomorphism from $\Gamma$ to a finite \'etale group
over $\Spec A$ is trivial), they coincide.
\end{enumerate}
In both parts the two-leg space is taken with morphism legs over $\Z$.
Charts with local underlying rings are discussed in
Remark~\ref{rem:gluing}.
\end{theorem}

\begin{proof}
(1) $\Z$ with its induced structure is the initial analytic ring, and
$R$ with the structure induced from $\Z$ admits at most one map to any
analytic ring, since $R$ is a localization of $\Z$; a map exists to
$A_i$ because $S$ is invertible in $A_i(*)$. So $\Spec R\to\Spec\Z$ is a
monomorphism, the maps $\Spec A_i\to\Spec R$ agree on overlaps and glue,
and Theorem~\ref{thm:mono} applies with $E=\Spec R$.
(2) The action map and the projection $\Gamma\times\Spec A\to\Spec A$
agree after composing with the monomorphism $\Spec A\to\Spec\Z$, hence
agree. The structure map $\pi$ has the unit section $s$, which splits
$\pi_*$. Since $\pi g_1=\pi g_2$, the legs agree modulo $K$. If every
homomorphism from $\Gamma$ to a finite \'etale group over $\Spec A$ is
trivial, every $\Gamma$-action on a finite \'etale $Z\to\Spec A$ (a
homomorphism $\Gamma\to\underline{\Aut}(Z)$) is trivial, so
$\pi^*$ is an equivalence and $K=1$.
\end{proof}

\begin{remark}
In (2), legs that differ must differ in $K$, i.e.\ in the
$\Gamma$-actions on trivial covers. The extreme case is
$B\Pi=[\Spec\Z/\Pi]$, where the relations of $\Pi$ are put into $\Gamma$
by hand, against (S8). Non-affine analytic stacks built from global
analytic rings of positive dimension (such as $\Z((T))_{>r}$) are not
covered by Theorem~\ref{thm:analytic}.
\end{remark}

\subsection{Ultrapowers}

\begin{theorem}[ultrapowers]\label{thm:ultra}
Let $\mathcal U$ be a non-principal ultrafilter on a set $J$,
$A=\prod_{\mathcal U}R$ the ultrapower, and $\iota:R\to A$ the diagonal.
\begin{enumerate}
\item $A$ is a B\'ezout domain, $A\otimes_\Z A$ is an integral domain,
and $\iota^*:\FEt(\Spec R)\to\FEt(\Spec A)$ is an equivalence; hence
$\iota_*:\pi_1^{\et}(\Spec A)\to\Pi$ is an isomorphism.
\item The two homomorphisms $\iota\otimes1,1\otimes\iota:R\to A\otimes_\Z A$
are equal. Hence the composites $\Spec(A\otimes_\Z A)\rightrightarrows
\Spec A\to\Spec R$ are equal, and the two legs
$\pi_1(\Spec(A\otimes_\Z A))\to\Pi$ coincide.
\item Every ring endomorphism of $R$ is the identity, so $A$ has no
coordinatewise Frobenius-type endomorphism; the internal construction
gives no partial Frobenius as in (S9).
\end{enumerate}
\end{theorem}

\begin{proof}
(1) By {\L}o\'s's theorem $A$ is a domain, $S$ is invertible in $A$,
and $\Q$ is algebraically closed in $\Frac(A)$ (an irreducible
$f\in\Q[x]$ of degree $\ge2$ has no root in $\Q$, hence none in
$\prod_{\mathcal U}\Q\supset\Frac(A)$). In characteristic $0$ this makes
$\Frac(A)$ a regular extension of $\Q$, so
$\Frac(A)\otimes_\Q\Frac(A)$ is a domain. Since $A$ is torsion-free,
hence flat over $\Z$, $A\otimes_\Z A$ embeds in it.

\emph{Full faithfulness.} Let $C$ be a connected finite \'etale
$R$-algebra of rank $d$. As $R$ is a principal ideal domain, $C\cong
R^d$ as a module. Fixing structure constants, ``$C$ has no idempotent
other than $0,1$'' is a first-order statement in the ring language with
parameters in $R$. So by {\L}o\'s's theorem
$C\otimes_R A\cong\prod_{\mathcal U}C$ is connected. By
\cite[Exp.~V, Prop.~6.9]{SGA1}, $\iota_*$ is surjective and $\iota^*$ is
fully faithful.

\emph{Essential surjectivity.} The B\'ezout property (for all $a,b$ there
are $d,x,y,u,v$ with $d=xa+yb$, $a=ud$, $b=vd$) is first-order, so it
passes from the principal ideal domain $R$ to $A$. Over a B\'ezout
domain every finitely generated projective module $P$ is free. Embed
$P$ in some $A^m$. The image of the last coordinate is a finitely
generated, hence principal, ideal, so it is $0$ or free of rank $1$. The
projection onto it therefore splits, with kernel a finitely generated
submodule of $A^{m-1}$; now induct on $m$. Let $C$ be a finite \'etale
$A$-algebra. Since $\Spec A$ is connected, $C$ has constant rank $d$,
so $C\cong A^d$ with structure constants $c_{ijk}\in A$ and unit
$e\in A^d$. Represent these by sequences $(c_{ijk}(t))_{t\in J}$,
$(e(t))_t$ in $R$. A finite free algebra is \'etale if and only if the
discriminant of its trace form is a unit. So ``commutative, associative,
with unit $e$, and \'etale'' is a first-order condition on the
parameters. By {\L}o\'s, for $\mathcal U$-almost all $t$ the constants
$c(t),e(t)$ define a finite \'etale $R$-algebra $C_t$ of rank $d$, and
$C\cong\prod_{\mathcal U}C_t$. A finite \'etale $R$-algebra is a product
of rings of $S$-integers of number fields unramified outside $S$. The
discriminant of such a field of degree $\le d$ is bounded in terms of
$d$ and $S$, because at a prime $p$ with ramification index $e$ the
exponent of the different is at most $e-1+v_L(e)$, with $v_L$ the
normalized valuation upstairs
\cite[Ch.~III, \S6, Rem.~1]{Ser}. Hermite's theorem
\cite[Ch.~III, Thm.~2.13]{Neu} then shows that there are only finitely
many isomorphism classes of finite \'etale $R$-algebras of rank $d$. So
$\mathcal U$-almost all $C_t$ are isomorphic to one $C_0$, and the
ultraproduct of these isomorphisms gives
$C\cong\prod_{\mathcal U}C_0\cong C_0\otimes_R A$. Hence $\iota^*$ is
essentially surjective, hence an equivalence, and $\iota_*$ is an
isomorphism.
(2) Both maps send $1\mapsto1$, so agree on $\Z$; each $s^{-1}$ with $s$
a product of primes in $S$ goes to the unique inverse of $s$ in
$A\otimes_\Z A$. Since $R$ is generated by $\Z$ and these inverses, the
maps are equal. Then Theorem~\ref{thm:mono} (or directly the equality of
the composites) gives the claim.
(3) An endomorphism of $R$ fixes $\Z$, hence the inverses of elements of
$S$.
\end{proof}

\subsection{The arithmetic site and the scaling site}
The \emph{arithmetic site} of Connes--Consani \cite{CC14} has underlying
topos $\widehat{\N^\times}$, the presheaves on the multiplicative monoid
$\N^\times$ (viewed as a one-object category), i.e.\ sets with an action
of $\N^\times$. The \emph{scaling site} \cite{CC17} has underlying topos
the semi-direct product of the half-line $[0,\infty)$ by $\N^\times$
acting by multiplication: sheaves $\mathcal F$ on $[0,\infty)$ with
compatible maps $\alpha_n:n^*\mathcal F\to\mathcal F$ for the maps
$x\mapsto nx$. Let $p$ be the canonical geometric morphism from the
scaling site to $\widehat{\N^\times}$, whose inverse image $p^*$ sends an
$\N^\times$-set to the constant sheaf with the induced maps, and let
$i_0$ be the geometric morphism from $\widehat{\N^\times}$ defined by
the equivariant stalk $i_0^*\mathcal F=\mathcal F_0$ with its
induced $\N^\times$-action ($0$ is fixed by all $x\mapsto nx$). For a
topos, $\FEt$ denotes the finite locally constant
objects: those $\mathcal F$ for which there is an epimorphism $U\to1$
with $\mathcal F\times U\cong\coprod_{i\in I}U$ over $U$, $I$ finite.

\begin{theorem}\label{thm:scaling}
\begin{enumerate}
\item $\FEt(\widehat{\N^\times})$ is equivalent to the category of
finite sets with an action of $\Q_{>0}^\times\cong\bigoplus_q\Z$ (sum over
primes). Hence its fundamental group is the profinite completion
$(\bigoplus_q\Z)^\wedge$, which is abelian. (This profinite completion
surjects onto $\prod_q\widehat\Z$ but is not equal to it: a homomorphism
$\bigoplus_q\Z\to\Z/m$ may be nonzero on infinitely many summands.)
\item Pullback along the canonical morphism from the scaling site to
$\widehat{\N^\times}$ is an equivalence on $\FEt$, with quasi-inverse
the stalk at $0$. Hence the scaling site also has fundamental group
$(\bigoplus_q\Z)^\wedge$.
\item Consequently, if $23\in S$, no homomorphism from the fundamental
group of either site to $\Pi$ is surjective: both fail (S7).
\end{enumerate}
\end{theorem}

\begin{proof}
(1) Let $X$ be a finite $\N^\times$-set. Every nonempty $U$ receives a
map from the free $\N^\times$-set $\N^\times$, so $X$ is locally constant
if and only if $X\times\N^\times\cong\coprod_{k}\N^\times$ over
$\N^\times$ (diagonal action). An isomorphism over $\N^\times$ is given
by $(i,n)\mapsto(f_i(n),n)$ with $f_i(mn)=mf_i(n)$, i.e.\
$f_i(n)=nx_i$ for $x_i=f_i(1)$; bijectivity on the fibre over $n$ says
that $x\mapsto nx$ is a bijection of $X$ (with $k=|X|$). Conversely if
all $n$ act bijectively, $(x,n)\mapsto(n^{-1}x,n)$ trivializes
$X\times\N^\times$. So $\FEt$ consists of finite sets on which
$\N^\times$ acts by bijections, i.e.\ finite sets with an action of the
group completion $\Q_{>0}^\times$, which is free abelian on the primes.

(2) Let $\mathcal F$ be finite locally constant on the scaling site.
Forgetting the $\N^\times$-structure is the inverse image of a
geometric morphism, so it preserves finite locally constant objects; on
the contractible, locally contractible space $[0,\infty)$, such sheaves
are constant. So $\mathcal F$ is the constant sheaf on its stalk
$\Sigma=\mathcal F_0$ at the fixed point $0$, global sections
$\mathcal F([0,\infty))\to\mathcal F_0$ are bijective, and each
$\alpha_n$ is a map of constant sheaves, i.e.\ a self-map of $\Sigma$,
equal to the induced action on the stalk at $0$. The equivariant stalk
preserves finite limits and colimits, hence finite locally constant
objects. By (1) the $\alpha_n$ are bijections. Hence the counit
$p^*p_*\mathcal F\to\mathcal F$ is an isomorphism, with $p_*\mathcal
F\cong\mathcal F_0$ equivariantly, and $i_0^*p^*\cong\mathrm{id}$. So
$p^*$ and $i_0^*$ are inverse equivalences on $\FEt$.

(3) Lemma~\ref{lem:Dv}: $\Pi$ has the non-abelian quotient $S_3$.
\end{proof}

\begin{figure}[ht]
\centering
\setlength{\unitlength}{1bp}
\begin{picture}(400,122)(0,0)
  \put(0,0){\includegraphics{figures/geom_scaling.pdf}}
  \put(106,108){\makebox(0,0){\footnotesize Scaling action on $[0,\infty)$}}
  \put(34,24){\makebox(0,0){\footnotesize $0$}}
  \put(76,24){\makebox(0,0){\footnotesize $x$}}
  \put(144,24){\makebox(0,0){\footnotesize $nx$}}
  \put(193,38){\makebox(0,0)[l]{\scriptsize $\infty$}}
  \put(110,69){\makebox(0,0){\scriptsize $x\mapsto nx$}}
  \put(34,70){\makebox(0,0){\scriptsize $n\cdot 0=0$}}
  \put(304,108){\makebox(0,0){\footnotesize Equivalence on $\FEt$}}
  \put(246,61){\makebox(0,0){\footnotesize $\FEt(\widehat{\N^\times})$}}
  \put(362,61){\makebox(0,0){\footnotesize $\FEt(\mathrm{Scal})$}}
  \put(301,78){\makebox(0,0){\scriptsize $p^*$}}
  \put(301,44){\makebox(0,0){\scriptsize $i_0^*$}}
  \put(304,22){\makebox(0,0){\footnotesize $\simeq\Fin(\Q_{>0}^\times)$ \scriptsize (abelian $\pi_1$)}}
\end{picture}
\caption{Connes--Consani scaling site (Theorem~\ref{thm:scaling}). Because $[0,\infty)$ is contractible and $0$ is fixed by every $x\mapsto nx$, pullback $p^*$ and the equivariant stalk $i_0^*$ at $0$ are inverse equivalences on $\FEt$, yielding abelian fundamental group $(\bigoplus_q\Z)^\wedge$.}\label{fig:scaling}
\end{figure}

\begin{table}[ht]
\centering\small
\renewcommand{\arraystretch}{1.24}
\begin{tabularx}{\textwidth}{@{}>{\raggedright\arraybackslash}p{3.4cm}
  >{\raggedright\arraybackslash}p{1.9cm}
  >{\raggedright\arraybackslash}p{2.3cm}
  >{\raggedright\arraybackslash}X@{}}
\toprule
\textbf{Framework} & \textbf{Result} & \textbf{Failure mode} & \textbf{Exact mechanism and boundary} \\
\midrule
Stacks over $\Z$ & Cor.~\ref{cor:stacks} & \textup{(Mono)} & $\Spec R\hookrightarrow\Spec\Z$ is a monomorphism, so $g_1^*\cong g_2^*$. \\
Prismatization-type stacks & Thm.~\ref{thm:syn} & \textup{(Mono)} on $\mathcal B_\Q$ & $\Spec\Q$, $B\mathbf G_{m,\Q}$, $[\A^1/\Gm]_\Q$ have $\FEt\simeq\FEt(\Spec\Q)$; global collapse needs $\pi_1$-density of $\mathcal Y_\Q$. \\
Analytic stacks & Thm.~\ref{thm:analytic} & \textup{(Mono)} & Covers with $A_i(*)\in\{R,\Q\}$ or $[\Spec A/\Gamma]$ ($A\otimes_\Z A\cong A$); positive-dimensional rings excluded. \\
Ultrapowers $\prod_{\mathcal U} R$ & Thm.~\ref{thm:ultra} & \textup{(Mono)}, \textup{(S9)} & $\iota\otimes 1 = 1\otimes\iota$ on $A\otimes_\Z A$ and $\FEt(R)\simeq\FEt(A)$ via Hermite; no coordinatewise Frobenius. \\
Arithmetic \& scaling sites & Thm.~\ref{thm:scaling} & \textup{(S7)} & $\pi_1\cong(\bigoplus_q\Z)^\wedge$ is abelian, so no surjection to $\Pi$ when $23\in S$. \\
\bottomrule
\end{tabularx}
\caption{Closure of the five global frameworks tested in Section~\ref{sec:bases} for morphism legs. Partial-Frobenius quotients with twisted legs (Remark~\ref{rem:twisted}) lie outside \textup{(S8$_{\mathrm{mor}}$)}.}\label{tab:frameworks}
\end{table}

%======================================================================
\section{Underdetermination of prime-by-prime Frobenius data}\label{sec:continuum}
%======================================================================
\secguide{Overview. Abandoning an intrinsic two-leg base and assembling crystalline Frobenius matrices $M_p\in G_c(\Z_p)$ prime by prime leaves $2^{\aleph_0}$ systems for $\GL_2$ and $\GL_3$, even after imposing integrality and exact Weil--Ramanujan purity, while relative connections and $\delta$-structures over $R$ add no coupling.}

\subsection{Local Frobenius data}
Let $G=\GL_n$ ($n=2,3$) with a cocharacter $\mu=(\mu_1,\dots,\mu_n)$,
and put $c=(\det\circ\mu)(-1)=(-1)^{\sum\mu_i}$ and
$G_c=\det^{-1}(c)$. We consider
\begin{gather*}
(\GL_2,\ \mu=(1,0),\ c=-1),\qquad
(\GL_3,\ \mu=(1,0,0),\ c=-1),\\
(\GL_3,\ \mu=(1,1,0),\ c=1),\qquad
(\GL_3,\ \mu=(2,1,0),\ c=-1).
\end{gather*}
A \emph{local Frobenius datum} at $p\notin S$ is a matrix
$M_p\in G_c(\Z_p)$. It defines the Breuil--Kisin-type transition
$A_p(u)=M_p\,\mu(u-p)$ over $\Z_p[[u]]$ (with $E(u)=u-p$) and the
\emph{crystalline Frobenius} $F_p:=A_p(0)=M_p\,\mu(-p)$. A
\emph{prime-by-prime system} is a sequence
$M=(M_p)_{p\notin S}\in\mathcal M:=\prod_{p\notin S}G_c(\Z_p)$, with no
condition linking different primes.

\begin{proposition}[companion data]\label{prop:companion}
For $a,b\in\Z_p$ the following matrices lie in $G_c(\Z_p)$, with the
stated characteristic polynomials of $F_p=M_p\mu(-p)$:
\begin{enumerate}
\item $\GL_2$, $\mu=(1,0)$: $M_p=\begin{pmatrix}0&1\\1&a\end{pmatrix}$,
$\det(X-F_p)=X^2-aX+p$.
\item $\GL_3$, $\mu=(1,0,0)$: $M_p=\begin{pmatrix}0&0&-1\\1&0&b\\0&1&a\end{pmatrix}$,
$\det(X-F_p)=X^3-aX^2-bX-p$.
\item $\GL_3$, $\mu=(1,1,0)$: $M_p=\begin{pmatrix}0&0&1\\1&0&b\\0&1&a\end{pmatrix}$,
$\det(X-F_p)=X^3-aX^2+pbX-p^2$.
\item $\GL_3$, $\mu=(2,1,0)$: $M_p=\begin{pmatrix}0&0&-1\\1&0&a\\0&1&a\end{pmatrix}$,
$\det(X-F_p)=(X-p)\bigl(X^2+(p-a)X+p^2\bigr)$.
\end{enumerate}
\end{proposition}

\begin{proof}
Direct computation: the determinants are $-1,-1,1,-1$, and
$\mu(-p)=\diag(-p,1)$, $\diag(-p,1,1)$, $\diag(-p,-p,1)$, $\diag(p^2,-p,1)$
respectively; expanding $\det(X-M_p\mu(-p))$ gives the stated
polynomials (checked also by computer algebra).
\end{proof}

\begin{theorem}[continuum of Frobenius systems]\label{thm:continuum}
In each of the four cases:
\begin{enumerate}
\item for every $p_0\notin S$ and every $a\in\Z_{p_0}$ there is a
system with $\tr F_{p_0}=a$ and $M_p$ fixed at all $p\ne p_0$; in
particular the trace at $p_0$ may be transcendental over $\Q$, and may
be an integer violating any prescribed archimedean bound;
\item the set of sequences $(\det(X-F_p))_{p\notin S}$ arising from
$\mathcal M$ has cardinality $2^{\aleph_0}$;
\item the set of such sequences that occur as the Frobenius
characteristic polynomials of $H^i(V_{\bar\Q},\Q_\ell)$ for a smooth
projective $V/\Q$ with good reduction outside $S$, or as the Satake
polynomials (in the sense of Definition~\ref{def:Laut}) of a cuspidal
automorphic representation of $\GL_n(\A_\Q)$ unramified outside $S$
whose infinitesimal character is that of an algebraic representation,
is countable.
\end{enumerate}
\end{theorem}

\begin{proof}
(1) and (2) follow from Proposition~\ref{prop:companion}: the trace is
$a$, which is arbitrary in $\Z_{p_0}$, and the product of infinitely many
sets of cardinality $2^{\aleph_0}$ indexed by a countable set has
cardinality $2^{\aleph_0}$. (3) Smooth projective varieties over $\Q$ are
defined by finitely many polynomials with rational coefficients, so
there are countably many, each with finitely many cohomology groups.

For the automorphic case, fix a level $K_f\subset\GL_n(\A_f)$ (an open
compact subgroup, maximal outside $S$) and an infinitesimal character
$\chi_\infty$. We show that only finitely many cuspidal $\pi$ have
$\pi^{K_f}\ne0$ and infinitesimal character $\chi_\infty$; compare
\cite{BJ}. (a) On $\R_{>0}$, embedded in the centre of $\GL_n(\R)$, the
central character is $\omega_\pi(x)=x^{s}$ with $s\in\C$ determined by
$\chi_\infty$. (b) Replace $\pi$ by $\pi\otimes|\det|^{-s/n}$. This
shifts $\chi_\infty$ by a fixed amount, and afterwards $\omega_\pi$ is
trivial on $\R_{>0}$ and on the open subgroup $Z\cap K_f$ of the finite
idelic centre. So it factors through the finite group
$\Q^\times\backslash\A^\times/\R_{>0}(Z\cap K_f)$, and only finitely
many central characters occur, all unitary. A cuspidal representation
with unitary central character is unitary. (c) By
Harish-Chandra, there are only finitely many irreducible
$(\mathfrak g,K_\infty)$-modules with a given infinitesimal character
\cite{BJ}. Choose one $K_\infty$-type in each, giving a finite set
$\Sigma$ of $K_\infty$-types. (d) Every $\pi$ in question contributes a
nonzero cusp form that is $K_f$-invariant, has $K_\infty$-type in
$\Sigma$, is annihilated by the kernel of $\chi_\infty$ in the centre
of $U(\mathfrak g)$, and has the given central character. These forms
span a finite-dimensional space \cite[Thm.~1]{HC}. Distinct $\pi$ give
orthogonal subspaces, so there are finitely many. Finally, there are
countably many levels $K_f$ and countably many infinitesimal characters
of algebraic representations.
\end{proof}

\subsection{Integrality and purity}
Fix now the cases $(\GL_2,\mu=(1,0))$ with weight $w=1$ and
$(\GL_3,\mu=(2,1,0))$ with weight $w=2$. For $p\notin S$ let
$\mathcal S_p$ be the finite set of integers
\[
\mathcal S_p=\{a\in\Z:|a|\le2\sqrt p\}\ (\GL_2),\qquad
\mathcal S_p=\{a\in\Z:-p\le a\le3p\}\ (\GL_3),
\]
and let $P_{p,a}$ be the polynomial of
Proposition~\ref{prop:companion}(1), resp.\ (4). Put
$\mathcal X^{\WR}:=\prod_{p\notin S}\mathcal S_p$ with the product of the
discrete topologies; it is a compact space, embedded in $\mathcal M$
through the companion matrices of Proposition~\ref{prop:companion}.
Distinct points of $\mathcal S_p$ have distinct traces.

\begin{theorem}[the Weil locus is still a continuum]\label{thm:WR}
For every $a\in\mathcal S_p$ the polynomial $P_{p,a}$ lies in $\Z[X]$,
all its complex roots have absolute value $p^{w/2}$, and
$\det F_p=p^{nw/2}$. The set $\mathcal X^{\WR}$ has cardinality $2^{\aleph_0}$,
and all but countably many of its points are neither motivic nor
automorphic in the sense of Theorem~\ref{thm:continuum}(3).
\end{theorem}

\begin{proof}
For $\GL_2$, $X^2-aX+p$ has discriminant $a^2-4p\le0$, so its roots are
complex conjugate with product $p$. For $\GL_3$, the roots are $p$ and
the roots of $X^2+(p-a)X+p^2$, whose discriminant $(p-a)^2-4p^2$ is
$\le0$ exactly when $-p\le a\le3p$; these have product $p^2$. In both
cases $|\mathcal S_p|\ge2$ for all $p$, so
$|\mathcal X^{\WR}|=2^{\aleph_0}$; apply
Theorem~\ref{thm:continuum}(3).
\end{proof}

\subsection{No coupling from connections or $\delta$-structures}

\begin{proposition}\label{prop:connections}
\begin{enumerate}
\item $\Omega^1_{R/\Z}=0$. Hence every connection on a vector bundle over
$\Spec R$ (relative to $\Z$) is zero.
\item For $p\notin S$, $R$ has exactly one $\delta_p$-structure, namely
$\delta_p(x)=(x-x^p)/p$, corresponding to the Frobenius lift
$\mathrm{id}_R$.
\end{enumerate}
\end{proposition}

\begin{proof}
(1) A derivation $D$ vanishes on $\Z$, and $0=D(ss^{-1})=sD(s^{-1})$
with $s$ invertible. (2) A $\delta_p$-structure gives the ring
endomorphism $\phi(x)=x^p+p\delta_p(x)$, which must be the identity;
since $p$ is a nonzerodivisor, $\delta_p(x)=(x-x^p)/p$. This lies in $R$:
for $x=m/s$ with $p\nmid s$, $x-x^p=s^{-p}(ms^{p-1}-m^p)$ and
$ms^{p-1}-m^p\equiv m-m^p\equiv0\pmod p$ by Fermat.
\end{proof}

So coupling between primes through connections (as for $G$-functions)
requires a positive-dimensional family over $\Spec R$.

\subsection{Field points do not detect torsor twists}

\begin{proposition}\label{prop:nodal}
Let $n\ge2$ and let $k$ be a field containing a primitive $n$th root of
unity $\zeta$,
let $B=\PP^1_k/(0\sim\infty)$ be the nodal curve, $\pi:\PP^1_B\to B$ the
projection, and $\mathcal L$ the line bundle on $B$ obtained from
$\OO_{\PP^1_k}$ by gluing the fibres at $0$ and $\infty$ via $\zeta$, so
that $\mathcal L^{\otimes n}\cong\OO_B$. Let $\mathcal E=\OO_{\PP^1_B}^n$
with a meromorphic automorphism $\phi$ defined on an open dense in
every fibre (a modification). Then
$(\mathcal E\otimes\pi^*\mathcal L,\phi\otimes1)$ has the same
determinant as $(\mathcal E,\phi)$, is not isomorphic to it, and becomes
isomorphic to it after pullback to every field-valued point
$\Spec K\to B$.
\end{proposition}

\begin{proof}
$\det(\mathcal E\otimes\pi^*\mathcal L)=\det\mathcal E\otimes\pi^*\mathcal
L^{\otimes n}\cong\det\mathcal E$. A section of $\mathcal L$ is a constant
$c$ on $\PP^1_k$ with $c=\zeta c$, so $H^0(B,\mathcal L)=0$ as
$\zeta\ne1$ (here $n\ge2$ is used); as
$\pi_*\OO_{\PP^1_B}=\OO_B$,
$\Hom(\OO^n,(\pi^*\mathcal L)^n)=H^0(B,\mathcal L)^{n^2}=0$, so the bundles
are not isomorphic. Every field-valued point of $B$ lifts to the
normalization $\PP^1_k$ (the node has the $k$-rational preimages
$0,\infty$), where $\mathcal L$ is trivial.
\end{proof}

\begin{figure}[ht]
\centering
\setlength{\unitlength}{1bp}
\begin{picture}(400,155)(0,0)
  \put(0,0){\includegraphics{figures/geom_nodal.pdf}}
  \put(42,108){\makebox(0,0)[r]{\footnotesize $\PP^1_k$}}
  \put(82,110){\makebox(0,0)[r]{\scriptsize $0$}}
  \put(188,110){\makebox(0,0)[l]{\scriptsize $\infty$}}
  \put(135,142){\makebox(0,0){\scriptsize glue fibres by $\times\zeta$}}
  \put(143,86){\makebox(0,0)[l]{\footnotesize $\nu$}}
  \put(52,22){\makebox(0,0)[r]{\footnotesize $B$}}
  \put(135,17){\makebox(0,0){\scriptsize node $0\sim\infty$}}
  \put(336,33){\makebox(0,0){\footnotesize $\Spec K$}}
  \put(288,86){\makebox(0,0)[l]{\scriptsize lifts to $\PP^1_k$}}
  \put(288,73){\makebox(0,0)[l]{\scriptsize ($\mathcal L|_K\cong K$)}}
\end{picture}
\caption{Nodal curve twist of Proposition~\ref{prop:nodal}. Gluing the fibres of $\OO_{\PP^1_k}$ at $0$ and $\infty$ via a primitive $n$th root of unity $\zeta$ produces a nontrivial line bundle $\mathcal L$ on $B=\PP^1_k/(0\sim\infty)$ with $\mathcal L^{\otimes n}\cong\OO_B$ and $H^0(B,\mathcal L)=0$, yet every field-valued point $\Spec K\to B$ lifts through the normalization $\nu$, trivializing $\mathcal L$.}\label{fig:nodal}
\end{figure}

\begin{remark}
Similarly, multiplying $\phi$ by a central $z\in\mu_n(\OO_B)$ does not
change the determinant, the projective or the adjoint record, but
multiplies the Frobenius on the standard representation by $z$; any
comparison that factors through $\PGL_n$-data is blind to independent
central signs at different primes.
\end{remark}

\subsection{Integral charts}
One may try to package a system $M\in\mathcal M$ into a global integral
ring with a Frobenius lift. We isolate the property such a chart would
need, without using any particular construction.

\begin{hypothesis}\label{hyp:T}
For every $M\in\mathcal M$
there is a normal domain $T(M)$, flat over $R$, with ring maps
$\epsilon_p:T(M)\to W_p$ to $p$-adic Witt rings for $p\notin S$
realizing the crystalline Frobenius $F_p=M_p\mu(-p)$, such that the
structure map induces $\pi_1^{\et}(\Spec T(M))\xrightarrow{\sim}\Pi$.
\end{hypothesis}

\begin{remark}[charts are $\pi_1$-blind]\label{rem:blind}
For each $M$, Hypothesis~\ref{hyp:T} identifies the fundamental group
of $\Spec T(M)$ with $\Pi$ by its structural map. Thus the group
with this map is independent of $M$. Every invariant of the pair, in
particular its $p$-adic first homology, which is where
Theorem~\ref{thm:pieces} locates the arithmetic signature, is the same
for all $2^{\aleph_0}$ systems of Theorem~\ref{thm:WR}. Such invariants
cannot separate the countably many motivic or automorphic systems.
\end{remark}

%======================================================================
\section{Rigidity of the automorphic locus}\label{sec:rigidity}
%======================================================================
\secguide{Overview. Inside the compact Weil--Ramanujan locus $\mathcal X^{\WR}$, changing even a single prime factor destroys every functional equation with fixed bad and archimedean factors (Figure~\ref{fig:splane}). Consequently, both the automorphic locus $\mathcal L_{\aut}$ and the $\ell$-adic Galois locus $\mathcal L_{\mathrm{Gal},\ell}$ are countable with empty interior and invisible to every condition depending on finitely many primes (Table~\ref{tab:loci}).}

Keep $\mathcal X^{\WR}$ for $(\GL_2,w=1)$ or $(\GL_3,w=2)$. For
$x=(a_p)\in\mathcal X^{\WR}$ write $F_p$ for a matrix with characteristic
polynomial $P_{p,a_p}$ and put, for $\operatorname{Re}s>1$,
\[
L(x,s)=\prod_{p\notin S}\det(1-F_pp^{-w/2-s})^{-1},\qquad
\widetilde L(x,s)=\prod_{p\notin S}\det(1-p^{w/2}F_p^{-1}p^{-s})^{-1}.
\]
The roots of $P_{p,a}$ are stable under $\alpha\mapsto p^w/\alpha$
(complex conjugation), so $\widetilde L(x,s)=L(x,s)$.

\emph{Conventions.} $\Frob_p$ denotes a geometric Frobenius at $p$. The
Galois representations of \cite{HLTT} depend on a fixed isomorphism
$\imath:\bar\Q_\ell\xrightarrow{\sim}\C$. Since every $P_{p,a}$ lies in
$\Z[X]$, a condition $\det(X-\rho(\Frob_p))=P_{p,a_p}$ does not depend on
$\imath$. Some changes of convention invert the Frobenius eigenvalues:
using arithmetic instead of geometric Frobenius, or attaching $\rho$ to
$\pi^\vee$ instead of $\pi$. Renormalized to weight $w$, such a change
replaces $\rho$ by $\rho^\vee(-w)$, which acts on eigenvalues by
$\alpha\mapsto p^w/\alpha$. The root set of every $P_{p,a}$ is stable
under this map, so no statement below depends on these choices.

\begin{definition}\label{def:Laut}
The \emph{automorphic locus} $\mathcal L_{\aut}\subset\mathcal X^{\WR}$
is the set of $x$ for which there is a cuspidal automorphic
representation $\pi$ of $\GL_n(\A_\Q)$, unramified outside $S$, whose
infinitesimal character is that of an irreducible algebraic
representation of $\GL_n$, such that for all $p\notin S$ the
characteristic polynomial of Frobenius on the unramified Weil group
representation $\mathrm{rec}_p(\pi_p\otimes|\det|^{(1-n)/2})$ is
$P_{p,a_p}$ (normalization of \cite{HLTT}). For $n=2,3$ and our weights
$w=n-1$ this says that the Satake parameters of $\pi_p$, multiplied by
$p^{(n-1)/2}=p^{w/2}$, are the roots of $P_{p,a_p}$.
For a level $N$ supported on $S$ and an infinitesimal character
$\chi_\infty$, $\mathcal L_{\aut}(N,\chi_\infty)$ is the subset with $\pi$
of that level and infinitesimal character.
\end{definition}

\begin{theorem}[finite perturbations destroy functional equations]\label{thm:perturb}
Let $x\in\mathcal X^{\WR}$ and suppose $\Lambda(s)=\Gamma_\infty(s)L_S(s)L(x,s)$
continues meromorphically and satisfies
$\Lambda(s)=\varepsilon N^{1/2-s}\widetilde\Lambda(1-s)$, where
$\widetilde\Lambda(s)=\widetilde\Gamma_\infty(s)\widetilde L_S(s)\widetilde
L(x,s)$, for nonzero meromorphic $\Gamma_\infty,\widetilde\Gamma_\infty,L_S,\widetilde
L_S$. Let $x'\in\mathcal X^{\WR}$ differ from $x$ at a nonempty finite
set $T_0$ of primes. Then $L(x',s)$ satisfies no functional equation
$\Lambda'(s)=\varepsilon'N'^{1/2-s}\widetilde\Lambda'(1-s)$ with the same
$\Gamma_\infty,\widetilde\Gamma_\infty,L_S,\widetilde L_S$, for any $N'>0$
and $\varepsilon'\in\C^\times$. Moreover, if $x\in\mathcal L_{\aut}$ then
$x'\notin\mathcal L_{\aut}$.
\end{theorem}

\begin{proof}
Put $R(s)=L(x',s)/L(x,s)=\prod_{p\in T_0}r_p(p^{-s})$ with
$r_p(z)=\det(1-F_pp^{-w/2}z)/\det(1-F'_pp^{-w/2}z)\in\C(z)$. All roots of
$P_{p,a}$ have modulus $p^{w/2}$, so all zeros and poles of every $r_p$
lie on the unit circle, and all zeros and poles of $R(s)$ lie on
$\operatorname{Re}s=0$. Choose $p_0\in T_0$; since
$P_{p_0,a'_{p_0}}\ne P_{p_0,a_{p_0}}$, $r_{p_0}$ is a nonconstant
rational function, with a zero or pole $e^{-i\theta_0}$ on the unit
circle. So $r_{p_0}(p_0^{-s})$ has a zero or pole at each
$s_k=i(\theta_0+2\pi k)/\log p_0$, $k\in\Z$. For $p_j\in T_0\setminus
\{p_0\}$, each of the finitely many zeros and poles $w$ of $r_{p_j}$
satisfies $p_j^{-s_k}=w$ for at most one $k$: two solutions $k\ne k'$
would give $(k-k')\log p_j/\log p_0\in\Z$, impossible as $\log p_j/\log p_0
\notin\Q$. Hence $R$ has a genuine zero or pole at $s_k$ for all but
finitely many $k$.

If both functional equations held, dividing them would give
$R(s)/R(1-s) = (\varepsilon'/\varepsilon)(N'/N)^{1/2-s}$ (using
$\widetilde L=L$ on $\mathcal X^{\WR}$). The zeros and poles of $R(1-s)$ lie
on $\operatorname{Re}s=1$, so the left side has infinitely many zeros or
poles on $\operatorname{Re}s=0$, while the right side is entire and
nowhere zero. Contradiction.

If $x,x'\in\mathcal L_{\aut}$ with representations $\pi,\pi'$, then
$\pi_p\cong\pi'_p$ for all $p\notin S\cup T_0$, since unramified
representations are determined by their Satake parameters. Each of
$\pi,\pi'$ is the twist of a unitary cuspidal representation by
$|\det|^t$ for a real $t$ read off from the absolute values of the Satake
parameters at any unramified prime, so the same $t$ serves for both.
Strong multiplicity one, in the form of \cite[Cor.~(4.10)]{JS}
(unitary cuspidal $\pi,\pi'$ with $\pi_v\cong\pi'_v$ for all $v$ outside
a finite set are isomorphic), applied to the unitary twists gives
$\pi\cong\pi'$, hence $x=x'$, a contradiction.
\end{proof}

\begin{figure}[ht]
\centering
\setlength{\unitlength}{1bp}
\begin{picture}(400,205)(0,0)
  \put(0,0){\includegraphics{figures/geom_splane.pdf}}
  \put(357,99){\makebox(0,0)[l]{\footnotesize $\operatorname{Re} s$}}
  \put(130,11){\makebox(0,0){\footnotesize $\operatorname{Re} s = 0$}}
  \put(200,11){\makebox(0,0){\footnotesize $\tfrac12$}}
  \put(270,11){\makebox(0,0){\footnotesize $\operatorname{Re} s = 1$}}
  \put(118,144){\makebox(0,0)[r]{\footnotesize zeros/poles of $R(s)$}}
  \put(118,122){\makebox(0,0)[r]{\footnotesize $s_k = \dfrac{i(\theta_0+2\pi k)}{\log p_0}$}}
  \put(282,144){\makebox(0,0)[l]{\footnotesize zeros/poles of}}
  \put(282,129){\makebox(0,0)[l]{\footnotesize $R(1-s)$}}
  \put(200,153){\makebox(0,0){\scriptsize $s\mapsto 1-s$}}
  \put(200,192){\makebox(0,0){\footnotesize $R(s)/R(1-s)=(\varepsilon'/\varepsilon)(N'/N)^{1/2-s}$ (entire, nowhere zero)}}
\end{picture}
\caption{Geometric mechanism of Theorem~\ref{thm:perturb}. Under exact Weil purity, a nontrivial perturbation at a finite set $T_0$ places infinitely many uncanceled zeros or poles $s_k$ of $R(s)=L(x',s)/L(x,s)$ on $\operatorname{Re}s=0$ (filled dots), while all zeros and poles of $R(1-s)$ lie on the disjoint line $\operatorname{Re}s=1$ (open circles).}\label{fig:splane}
\end{figure}

\begin{corollary}[invisibility at finitely many primes]\label{cor:invisible}
\begin{enumerate}
\item $\mathcal L_{\aut}$ has empty interior in $\mathcal X^{\WR}$.
\item For every finite set $T_0$ of primes, every nonempty fibre of the
projection $\pi_{T_0}:\mathcal X^{\WR}\to\prod_{p\in T_0}\mathcal S_p$
contains $2^{\aleph_0}$ points outside $\mathcal L_{\aut}$. Hence no
condition that depends only on the data at finitely many primes
(algebraic, formal or rigid-analytic) cuts out $\mathcal L_{\aut}$, or
even a nonempty countable subset of $\mathcal X^{\WR}$.
\end{enumerate}
\end{corollary}

\begin{proof}
A nonempty fibre of $\pi_{T_0}$ is $\prod_{p\notin S\cup T_0}\mathcal
S_p$, of cardinality $2^{\aleph_0}$ (Theorem~\ref{thm:WR}), and
$\mathcal L_{\aut}$ is countable (Theorems~\ref{thm:continuum}(3) and
\ref{thm:autlocus}(1)). (1) Every nonempty open set contains such a
fibre, so it is not contained in the countable set $\mathcal L_{\aut}$.
Theorem~\ref{thm:perturb} gives a sharper reason: changing one
coordinate of a point of $\mathcal L_{\aut}$ always leaves $\mathcal
L_{\aut}$. (2) The first claim is immediate. A condition depending
only on the data at $T_0$ cuts out a union of fibres, each empty or of
cardinality $2^{\aleph_0}$, so it is never a nonempty countable set.
\end{proof}

Conditions involving infinitely many primes are not excluded by
Corollary~\ref{cor:invisible}(2); part (1) only excludes open ones.

\begin{proposition}[semilocal prime-orbit tests]\label{prop:semilocal}
For $f\in C_c^\infty(\R_+^\times)$ with support in $[e^{-A},e^A]$ and
$x\in\mathcal X^{\WR}$, the prime-orbit sum
\[
\Psi(x,f)=\sum_{p\notin S}\sum_{k\ge1}\frac{\log p}{p^{kw/2}}\tr(F_p^k)f(p^k)
\]
(modelled on the contribution of the periodic orbits of length
$k\log p$ of the scaling flow on the adele class space $\A_\Q/\Q^\times$
in Connes' trace formula \cite{Con}) has finitely many nonzero terms and
depends only on
$\pi_{T_A}(x)$, $T_A=\{p\notin S:p\le e^A\}$. Hence every condition
defined by finitely many such tests has $2^{\aleph_0}$ points outside
$\mathcal L_{\aut}$ in each nonempty fibre.
\end{proposition}

\begin{proof}
$f(p^k)=0$ unless $p^k\le e^A$, and $\tr(F_p^k)$ depends only on $a_p$.
Apply Corollary~\ref{cor:invisible}(2) to the union of the $T_{A_j}$.
\end{proof}

\begin{theorem}[most Frobenius data are not Galois]\label{thm:comparison}
Assume $2\in S$ and fix a prime $\ell$. Let $\mathcal L_{\mathrm{Gal},\ell}\subset\mathcal
X^{\WR}$ be the set of $x$ for which there is a continuous
$\rho:\pi_1^{\et}(\Spec R[1/\ell])\to\GL_n(K)$, $K/\Q_\ell$ finite, with
$\det(X-\rho(\Frob_p))=P_{p,a_p}$ for all $p\notin S\cup\{\ell\}$.
\begin{enumerate}
\item $\mathcal L_{\mathrm{Gal},\ell}$ is nonempty and has empty interior;
in particular there is no assignment of such a $\rho$ to every point of
$\mathcal X^{\WR}$.
\item For a fixed $K$, the set of $x$ admitting a semisimple such $\rho$
with values in $\GL_n(K)$ is finite.
\item $\mathcal L_{\mathrm{Gal},\ell}$ is countable.
\end{enumerate}
\end{theorem}

\begin{proof}
Nonemptiness. The curve $E:y^2=x^3-x$ has discriminant $64$, so good
reduction outside $2\in S$. For $\GL_2$ take $\rho=H^1(E_{\bar\Q},\Q_\ell)$, with
$\det(X-\rho(\Frob_p))=X^2-a_p(E)X+p$ and $|a_p(E)|\le2\sqrt p$. For
$\GL_3$ take $\rho=\mathrm{Sym}^2H^1(E_{\bar\Q},\Q_\ell)$: with
eigenvalues $\alpha,\beta$ on $H^1$ ($\alpha\beta=p$), the eigenvalues
are $\alpha^2,p,\beta^2$ and
$\det(X-\rho(\Frob_p))=(X-p)(X^2+(p-a)X+p^2)$ with
$a=a_p(E)^2-p\in[-p,3p]$. In both cases the point lies in
$\mathcal X^{\WR}$ (choose $a_\ell$ arbitrarily if $\ell\notin S$).

Perturbation. Let $x\in\mathcal L_{\mathrm{Gal},\ell}$ with $\rho$, and
$x'$ equal to $x$ except at one prime $p_0\notin S\cup\{\ell\}$, where
$\tr F'_{p_0}\ne\tr F_{p_0}$. If $x'$ had $\rho'$, then over a common
finite extension $L/\Q_\ell$ the continuous functions $\tr\rho$ and
$\tr\rho'$ agree on $\Frob_p$ for all $p\notin S\cup\{\ell,p_0\}$; these
are dense by Chebotarev, so $\tr\rho=\tr\rho'$, and evaluating at
$\Frob_{p_0}$ gives a contradiction. Since every basic open set leaves
infinitely many such $p_0$ free, (1) follows.

(2) By Faltings' criterion \cite{Fal} (in the form \cite[Thm.~6]{DR}),
there is a finite set $T$ of primes outside $S\cup\{\ell\}$ such that a
continuous semisimple $\rho:\Gal(\bar\Q/\Q)\to\GL_n(K)$ unramified outside
$S\cup\{\ell\}$ is determined up to isomorphism by $\tr\rho(\Frob_p)$,
$p\in T$. These traces lie in the finite sets $\mathcal S_p$, so there
are finitely many such $\rho$; each determines $x$ away from $\ell$, and
there are $|\mathcal S_\ell|$ choices at $\ell$ if $\ell\notin S$.

(3) If $x$ admits some $\rho$ with values in $\GL_n(K)$, its
semisimplification also has values in $\GL_n(K)$ and the same
characteristic polynomials. So $\mathcal L_{\mathrm{Gal},\ell}$ is the
union over $K$ of the finite sets in (2). There are countably many
finite extensions $K/\Q_\ell$ inside $\bar\Q_\ell$.
\end{proof}

\begin{theorem}[what does cut the continuum]\label{thm:autlocus}
\begin{enumerate}
\item For each $N$ and $\chi_\infty$, $\mathcal L_{\aut}(N,\chi_\infty)$ is
finite, and $\mathcal L_{\aut}$ is countable.
\item Assume $\ell\in S$. Then $\mathcal L_{\aut}\subset\mathcal
L_{\mathrm{Gal},\ell}$.
\end{enumerate}
\end{theorem}

\begin{proof}
(1) This is the argument in the proof of Theorem~\ref{thm:continuum}(3),
which uses \cite[Thm.~1]{HC} and the reductions recalled there.
(2) Theorem~A of \cite{HLTT}, applied with $E=\Q$ (totally real), gives
for each $\pi$ as in Definition~\ref{def:Laut} a continuous semisimple
$\rho:\Gal(\bar\Q/\Q)\to\GL_n(\bar\Q_\ell)$ which, at every prime
$q\ne\ell$ where $\pi$ is unramified, is unramified with
$\rho|_{W_{\Q_q}}^{\mathrm{ss}}\cong\mathrm{rec}_q(\pi_q\otimes
|\det|^{(1-n)/2})$. Since $\ell\in S$, this covers every $p\notin S$, so
$\rho$ factors through $\Pi$ and has the required characteristic
polynomials. A continuous representation of a profinite group into
$\GL_n(\bar\Q_\ell)$ takes values in $\GL_n(K)$ for some finite
$K/\Q_\ell$ (Baire category).
\end{proof}

\begin{remark}[analytic characterization]\label{rem:converse}
The Euler factors outside $S$ must first admit completion with
compatible local data at $S$ and infinity. In rank two one can impose
Weil's weight-two hypotheses \cite{Wei} for the weight-two sublocus.
In rank three take an irreducible generic admissible restricted product
with the prescribed unramified factors, algebraic infinitesimal character
and automorphic central character. Absolute convergence far to the right
follows from the unitary bounds outside $S$. Require the completed
twists by every unitary idele class character and their duals to be
entire, bounded in vertical strips and related by their standard local
epsilon factors. By \cite[Thm.~3.3]{Cog} these conditions imply cuspidal
automorphy, and cuspidal automorphic representations satisfy them.
Restricting twists to those unramified at a nonempty finite set of
finite places gives only agreement off that set with an automorphic
representation. Compare the different twisting family in
\cite[p.~190, Thm.~2]{CPS}, which goes up to rank $n-1$.
\end{remark}

\begin{remark}[interpretation, not a theorem]\label{rem:interpretation}
Theorem~\ref{thm:WR}, Corollary~\ref{cor:invisible},
Proposition~\ref{prop:semilocal} and Theorem~\ref{thm:autlocus} suggest
the following reading (summarized in Table~\ref{tab:loci}). The local data leave a continuum. Each
finite-prime test that admits one point still admits a continuum,
including the indicated compactly supported prime-orbit tests. The
converse conditions impose a global analytic constraint. Merely
selecting a countable subset has no such implication.
\end{remark}

\begin{table}[ht]
\centering\small
\renewcommand{\arraystretch}{1.24}
\begin{tabularx}{\textwidth}{@{}>{\raggedright\arraybackslash}p{3.3cm}
  >{\raggedright\arraybackslash}p{1.9cm}
  >{\raggedright\arraybackslash}p{3.0cm}
  >{\raggedright\arraybackslash}X@{}}
\toprule
\textbf{Locus} & \textbf{Cardinality} & \textbf{Topology in $\mathcal X^{\WR}$} & \textbf{Governing result} \\
\midrule
$\mathcal M = \prod_{p\notin S} G_c(\Z_p)$ & $2^{\aleph_0}$ & ambient product & Thm.~\ref{thm:continuum} (arbitrary local traces) \\
$\mathcal X^{\WR} = \prod_{p\notin S}\mathcal S_p$ & $2^{\aleph_0}$ & compact Cantor space & Thm.~\ref{thm:WR} (integrality + exact Weil purity) \\
$\mathcal L_{\mathrm{Gal},\ell}$ ($\ell$-adic Galois) & $\aleph_0$ & empty interior & Thm.~\ref{thm:comparison} (Faltings + Chebotarev) \\
$\mathcal L_{\aut}$ (cuspidal automorphic) & $\aleph_0$ & empty interior & Thms.~\ref{thm:perturb}, \ref{thm:autlocus}; Cor.~\ref{cor:invisible} \\
$\mathcal L_{\aut}(N,\chi_\infty)$ & finite & finite subset & Thm.~\ref{thm:autlocus}(1) (Harish-Chandra) \\
\bottomrule
\end{tabularx}
\caption{Nested hierarchy of prime-by-prime Frobenius data in Sections~\ref{sec:continuum} and~\ref{sec:rigidity} ($\ell\in S$ for $\mathcal L_{\aut}\subset\mathcal L_{\mathrm{Gal},\ell}$).}\label{tab:loci}
\end{table}

\partbanner{Part II}{Positive substitutes:\\ringed positions, fusion, and descent}{Construction of the $I$-leg ringed position topos $\bY_I$ realizing the first surviving relaxation of Part~I, Clebsch--Gordan fusion on a proper Hecke incidence space, and effective arithmetic fpqc descent with its torsor obstruction for rank-two closings.}

\section{The ringed position topos}\label{sec:positions}
\secguide{Overview. For any finite set $I$ we construct a Grothendieck topos $\bY_I\simeq\bY_1\times_{\bB}\cdots\times_{\bB}\bY_1$ equipped with an internal ring $\cH$, Cartier sections $y_i$, and supplied marked local rings $\cK_i$. A free integral chart $a_I$ and a K\"unneth theorem for $\bX_R^I$ identify $\FLC$ with $\Fin_{\cont}(\Pi^I)$ on $\bY_I$ and on both opens $\bV_I\subset\bU_I$ (Figure~\ref{fig:position}), while commuting partial transports act by Frobenius at returns.}

\subsection{Arithmetic tests and primitive sections}

\begin{definition}\label{def:test}
An \emph{arithmetic test} is a pair $(H,\sigma)$. Here $H$ is a nonzero
$R$-algebra without $\Z$-torsion, and $\sigma$ is an automorphism of $H$
with $\sigma(a)\equiv a^p\pmod{pH}$ for every $p\in\cP$ and $a\in H$.
For $y\in H$ and $p\in\cP$ put $\delta_py=(\sigma y-y^p)/p\in H$. A
\emph{primitive section} is a regular nonunit $y\in H$ with
$(p,y,\delta_py)=H$ for all $p\in\cP$. We think of it as the graph
$X=y$ in $\mathbf A^1_H$, a Cartier divisor.
\end{definition}

If $y$ is primitive then so is $\sigma^ny$ for all $n\in\Z$. Indeed
$\delta_p(\sigma y)=\sigma(\delta_py)$.

\begin{definition}\label{def:supply}
A \emph{supply} $c=(H_c,\sigma_c,L_c)$ is an arithmetic test with a
subset $L_c\subset H_c$ of primitive sections. The subset is a union of
finitely many $\sigma$-orbits and may be empty. An arrow $c\to d$ is an
$R$-algebra map $u:H_c\to H_d$ with $u\sigma_c=\sigma_du$ and
$u(L_c)\subset L_d$. Write $\Sup$ for this category, taken in a fixed
universe. For finite $I$ let $\Sel_I$ be the category of pairs
$(c,\alpha)$ with $\alpha:I\to L_c$. Its arrows are the arrows $u$ of
$\Sup$ with $u\alpha=\alpha'$.
\end{definition}

No exponents and no correction maps for periods are part of an arrow.
Thus a section can acquire a shorter period after specialisation, and
two sections can merge.

\subsection{Diagram topoi}

Let $C$ be a small category with a pseudofunctor $c\mapsto E_c$ to
Grothendieck topoi and inverse images $u^*:E_c\to E_d$ for $u:c\to d$.
Write $\Lax^-(E)$ for the category of families $(A_c)$ with comparison
maps $A_d\to u^*A_c$, and $\Lax^+(E)$ for families with maps
$u^*A_c\to A_d$. Both are subject to the evident coherence.

\begin{lemma}\label{lem:lax}
Both categories are Grothendieck topoi. Colimits and finite limits are
computed componentwise, and the evaluations form a jointly conservative
family of inverse images. On a finite locally constant object all
comparisons are invertible. Conversely, a diagram with invertible
comparisons whose components are locally constant of one fixed finite
cardinality is finite locally constant.
\end{lemma}

\begin{proof}
The componentwise statements hold because each $u^*$ preserves
colimits and finite limits. Giraud's axioms other than the existence of a
generating set follow. A generating set is obtained by the usual
bounded-subobject argument. Fix an infinite cardinal $\mu$ bounding
presenting sites of all $E_c$ and the index category. Every section at
one vertex is contained in a subdiagram whose components are generated by
at most $\mu$ sections. Build it by enlarging the components countably
often so that they accommodate all comparisons, and take the union. Such
diagrams form a set up to isomorphism. Then apply Giraud's theorem
\cite[IV, Th.~1.2]{SGA4}. A natural transformation between inverse
images is an isomorphism on finite locally constant objects: check this
on a trivialising cover, using naturality on constant summands. For the
converse, the object of enumerations without repetition is a diagram
because the comparisons are invertible. It covers the terminal object
and trivialises the given diagram.
\end{proof}

\begin{lemma}\label{lem:closedsub}
Let $C'\subset C$ be a full subcategory stable under passage to targets
(if $c\in C'$ and $c\to d$ then $d\in C'$). Restriction to $C'$ is the
inverse image of a closed embedding $\Lax^-(E|_{C'})\to\Lax^-(E)$. It
is the closed complement of the subterminal $U$ that equals $1$ off $C'$
and $0$ on $C'$. Dually, if $C'$ is stable under passage to sources,
the subterminal equal to $1$ on $C'$ and $0$ off it defines an open
subtopos equivalent to $\Lax^-(E|_{C'})$.
\end{lemma}

\begin{proof}
Stability under targets is exactly what is needed for $U$ to be a
subobject of $1$ in $\Lax^-$: a comparison $U_d\to u^*U_c$ must exist.
Restriction to $C'$ has a fully faithful right adjoint, which inserts
the terminal object off $C'$. Its essential image consists of the
objects whose restriction to $U$ is terminal. This is the closed
complement of $U$. The open case is the slice $\Lax^-(E)/U'$, and a
sheaf over $U'$ is initial off $C'$.
\end{proof}

\subsection{Marked local rings}

Use the site $\mathrm{Aff}^{\rm fp}_R$ of affine schemes of finite
presentation over $R$ with the \'etale topology and finite jointly
surjective covering families. An $R$-algebra object $K$ in a topos
satisfies the \emph{\'etale lifting rule} if for every such family
$\{\Spec B_j\to\Spec B\}$ the solution objects $\Hom(B_j,K)$ jointly
cover $\Hom(B,K)$. In sets this says that every map $B\to K$ lifts to some
$B_j$. The rule is a set of geometric sequents. The Zariski covers make
$K$ local and nonzero. Algebraically closed fields satisfy the rule.

For an $R$-algebra $A$ let $\bX_A$ be the classifying topos of
$A$-algebras satisfying the lifting rule. Existence of classifying topoi
for geometric theories is \cite[\S X.6]{MM} (see also \cite[\S D3.1]{Elephant}
and \cite{Caramello}).

\begin{lemma}\label{lem:classifier}
$\bX_A$ is the big \'etale topos of $\mathrm{Aff}^{\rm fp}_A$. Its finite
locally constant objects are the finite \'etale $A$-algebras, with arrows
reversed.
\end{lemma}

\begin{proof}
A finite-limit preserving functor from $\mathrm{Aff}^{\rm fp}_A$
to a topos is the same as an $A$-algebra object: evaluate on the affine
line, and recover the functor from finite systems of equations. By
Diaconescu's theorem \cite[\S\S VII.7--9]{MM}, continuity for the \'etale
topology over $A$ is the lifting rule for covers over $A$. Every such
cover descends to an \'etale cover over a finitely presented $R$-subalgebra
of $A$, since $R$ is noetherian. Hence the rule over $R$ and the rule over
$A$ agree on $A$-algebras. This is the classification of strictly
henselian local rings by the big \'etale topos \cite{Hakim}. Finite
locally constant objects are trivialised by \'etale covers of the
terminal object. Descent of finite disjoint unions of copies of the
terminal object gives finite \'etale $A$-algebras \cite[Tag 03RV]{Stacks}.
\end{proof}

\begin{definition}\label{def:marked}
Let $c$ be a supply. The theory $\mathbb T_c$ has one sort $K_y$ for each
$y\in L_c$, an $R$-algebra structure with a ring map
$H_c/(y)\to K_y$ satisfying the lifting rule, and ring isomorphisms
$t_y:K_y\to K_{\sigma y}$ over the isomorphism $H_c/(y)\cong H_c/(\sigma y)$
induced by $\sigma$. Write $t_y^{(k)}$ for the composites, including
negative ones. The theory imposes the \emph{residue law}
\begin{equation}\label{eq:law}
t^{(k)}_y(a)-a^{p^k}\in pK_y\qquad(p\in\cP,\ a\in K_y)
\end{equation}
whenever $k>0$ and $\sigma^ky=y$. Let $E_c$ be its classifying topos. An
arrow $u:c\to d$ restricts models at $d$ to models at $c$ (put
$K_y:=K_{u(y)}$ by restriction of scalars). Every period of $y$ is a period
of $u(y)$, so the law is preserved. This defines a pseudofunctor with
inverse images $u^*:E_c\to E_d$.
\end{definition}

The law \eqref{eq:law} uses one existential quantifier and is
geometric. It is imposed on the rings, without naming a finite cover, and
it extends to the marked rings the residue rule that the test satisfies on
return. No condition is imposed on monodromy.

\begin{lemma}\label{lem:freeorbit}
If all $\sigma$-orbits of $L_c$ are free, choose one member $b$ in each.
Then $E_c\simeq\prod_b\bX_{H_c/(b)}$, the product being taken over $\Set$.
\end{lemma}

\begin{proof}
On a free orbit the law \eqref{eq:law} is vacuous. A model on the orbit
is determined up to unique isomorphism by its ring at $b$: transport it
to $\sigma^nb$ by the $t$'s. Conclude by the universal property of
products of classifying topoi.
\end{proof}

\subsection{Extension rows and the position topos}

Let $\cG=\Lax^+(E)$ over $\Sup$. For a supply $c$ let $Y_c\in\cG$ be the
object with value the constant set $\Hom_{\Sup}(c,d)$ at $d$, with
postcomposition as comparison. Put $\widehat E_c=\cG/Y_c$. An object of
$\widehat E_c$ has one entry $M(r)\in E_d$ for each arrow $r:c\to d$,
including the identity, with plus comparisons $v^*M(r)\to M(vr)$. For
$u:c\to c'$, pullback along $Y_{c'}\to Y_c$ (precomposition with $u$)
is an inverse image $\widehat E_c\to\widehat E_{c'}$. It has a left adjoint,
given by composition of structure maps.

\begin{definition}\label{def:Y}
The \emph{position topos} is $\bY_I=\Lax^-(\widehat E)$ over $\Sel_I$, and
$\bB=\bY_\varnothing$. An object $M$ has entries $M(c,\alpha,r)\in E_d$
for $(c,\alpha)\in\Sel_I$ and $r:c\to d$. It has inner comparisons
$v^*M(c,\alpha,r)\to M(c,\alpha,vr)$ and outer comparisons
$M(c',\alpha',r')\to M(c,\alpha,r'u)$ for $u:(c,\alpha)\to(c',\alpha')$. Let
$\bU_I$ (respectively $\bV_I$) be the open subtopos given by the sources
with $\alpha$ injective (respectively with the $\alpha(i)$ in pairwise
distinct $\sigma$-orbits). These conditions are stable under passage to
sources, so Lemma~\ref{lem:closedsub} applies, and
$\bV_I\subset\bU_I\subset\bY_I$.
\end{definition}

At an entry $r$ the images $r\alpha(i)$ may coincide even when $(c,\alpha)$
lies in $\bV_I$. The two directions of variance for an object $M\in\bY_I$ are:
\begin{align*}
&\text{\emph{inner} ($+$) along } v\colon d\to d'\colon && v^*M(c,\alpha,r) \longrightarrow M(c,\alpha,vr), \\
&\text{\emph{outer} ($-$) along } u\colon c\to c'\colon && M(c',\alpha',r') \longrightarrow M(c,\alpha,r'u).
\end{align*}

\begin{proposition}\label{prop:power}
For finite $I$ there is a canonical equivalence of Grothendieck topoi
$\bY_I\simeq\bY_1\times_{\bB}\cdots\times_{\bB}\bY_1$ (an iterated
$2$-fibre product), natural for substitutions of slots.
\end{proposition}

\begin{proof}
Let $L:\Sup\to\Set$, $c\mapsto L_c$. Then $\Sel_I$ is the category of
elements of $L^I$, and it suffices to show
$\bB[L\times K]\simeq\bB[L]\times_\bB\bB[K]$ for set functors $L,K$. Here
$\bB[L]$ denotes the minus diagram over the category of elements. A site
for $\bB$ has objects $(c,A\to Y_c)$, with $A$ in a small generating full
subcategory of $\cG$ closed under finite limits. An arrow $(a,D)\to(c,A)$
is a pair consisting of $u:a\to c$ and a map $D\to u_!A$ in $\widehat E_a$,
where $u_!$ is the left adjoint above. Covers are jointly epimorphic
families at fixed $c$. A site for $\bB[L]$ is obtained by adding a label
$l\in L_c$, transported along $u$. By Diaconescu's theorem
\cite[\S\S VII.7--9]{MM}, a geometric morphism $g:F\to\bB$ corresponds to a flat
continuous functor $J$. A lift through $\bB[L]$ is equivalent to a family
of decompositions $J(c,A)=\coprod_{l\in L_c}J(c,A)_l$, natural in the
site and carrying parts along $L(u)$. Indeed, pulling back to the labelled
site sends a representable to the coproduct of its labelled copies, and
the filtering conditions are checked by refining local elements by the
partition. A pair of such decompositions, for $L$ and for $K$, is the
same as one decomposition indexed by $L_c\times K_c$: intersect the parts,
and recover the factors as marginals. Natural transformations correspond
on both sides to maps preserving parts.
\end{proof}

\subsection{The internal ring and the repetition locus}

At the entry $(c,\alpha,r:c\to d)$ put
\[
\cH=\underline{H_d},\qquad y_i=r(\alpha(i))\in H_d,\qquad
\cK_i=K_{r(\alpha(i))},
\]
where $\underline{H_d}$ is the constant ring and $K_y$ is the generic
model of $\mathbb T_d$. The inner comparisons on $\cH$ are the test maps.
On the $\cK_i$ they are the canonical identifications of the classifying
construction. The outer comparisons are identities, because
$r'\alpha'(i)=r'u\alpha(i)$. So $\cH$ comes from $\bB$, the $y_i$ are global
sections, and the maps $\cH/(y_i)\to\cK_i$ are arrows of $\bY_I$. The
automorphism $T_i$ of $\Sel_I$ that replaces $\alpha(i)$ by $\sigma\alpha(i)$
induces an automorphism of $\bY_I$, and the $t_y$ give isomorphisms
$t_i:\cK_i\to T_i^*\cK_i$. Each $\cK_i$ satisfies the lifting rule, since
the rule is geometric and holds on every entry. Hence $\cK_i$ defines a
geometric morphism $\rho_i:\bY_I\to\bX_R$. Regularity of $y_i$,
primitivity and the nonunit condition hold on every entry, hence
internally. For example, the graph $X=y_i$ in $\PP^1_\cH$ is a Cartier
divisor meeting the zero section in the mark. In particular the
elementary modification $\diag(1,X-y_i)$ is an honest map of locally
free $\cH[X]$-modules.

\begin{proposition}\label{prop:repetition}
Let $i\ne j$ and let $W\subset 1$ be the subterminal $\{y_i=y_j\}$; at an
entry it is $1$ if and only if $r\alpha(i)=r\alpha(j)$. Let
$\Delta_{ij}\subset\bY_I$ be the closed subtopos given by restriction to
the sources with $\alpha(i)=\alpha(j)$
(Lemma~\ref{lem:closedsub}). Then $\Delta_{ij}$ is the largest closed
subtopos contained in the open subtopos of $W$. On $\Delta_{ij}$ one has
$\bY_I|_{\Delta_{ij}}\simeq\bY_{I/(i\sim j)}$. The same holds for the
equalities $y_i=\sigma^ny_j$, and for coincidence of orbits, using the
countable union of the equaliser opens.
\end{proposition}

\begin{proof}
$W$ is a subterminal: equality persists under $v$, and the outer
comparisons are identities. Let $U$ be the subterminal equal to $1$ at
all entries whose source satisfies $\alpha(i)\ne\alpha(j)$. Its closed
complement is $\Delta_{ij}$, and $U\vee W=1$ because every entry has
either $\alpha(i)\ne\alpha(j)$ or $r\alpha(i)=r\alpha(j)$. So $\Delta_{ij}$ lies
in $W$. Conversely, let a closed subtopos with open complement $V$ lie in
$W$, that is, $V\vee W=1$. Joins are computed entrywise. At the identity
row of a source with $\alpha(i)\ne\alpha(j)$ the object $W$ is initial, so $V$
is terminal there. The inner comparisons $r^*V(\mathrm{id})\to V(r)$ then
make $V$ terminal at all entries of that source. Hence $U\le V$. On
$\Delta_{ij}$ the selections are tuples on the set of parts.
\end{proof}

An equality of the ring elements alone is weaker than repetition.
Two independent universal sections can specialise to one section, and the
corresponding row lies in $W$ and also in $\bU_I$.

\subsection{The free chart}

\begin{lemma}[free chart]\label{inp:free}
For finite $I$ there are objects $a_I,a_I^{(2)}$ of $\Sel_I$ and arrows
$\iota_1,\iota_2:a_I\to a_I^{(2)}$ and $\varrho:a_I^{(2)}\to a_I$ with
$\varrho\iota_1=\varrho\iota_2=\mathrm{id}$, satisfying the following.
\begin{enumerate}
\item In $a_I$ and $a_I^{(2)}$ the selected sections lie in pairwise
distinct free orbits, and $L$ consists of exactly these orbits. In
particular both lie in $\bV_I$.
\item Every $(c,\alpha)\in\Sel_I$ receives an arrow from $a_I$. Any two
arrows $f,g:a_I\to(c,\alpha)$ factor as $f=h\iota_1$, $g=h\iota_2$ for some
$h:a_I^{(2)}\to(c,\alpha)$.
\item For both objects and every $i$, the ring $H/(\alpha(i))$ is nonzero,
$\Spec H/(\alpha(i))$ is connected, and $\FEt(R)\to\FEt(H/(\alpha(i)))$ is an
equivalence.
\end{enumerate}
\end{lemma}

\begin{center}
\setlength{\unitlength}{1bp}
\begin{picture}(300,72)(0,0)
  \put(0,0){\includegraphics{figures/geom_freechart.pdf}}
  \put(52,43){\makebox(0,0){\small $a_I$}}
  \put(148,43){\makebox(0,0){\small $a_I^{(2)}$}}
  \put(252,43){\makebox(0,0){\small $(c,\alpha)$}}
  \put(98,58){\makebox(0,0){\scriptsize $\iota_1,\iota_2$}}
  \put(98,7){\makebox(0,0){\scriptsize $\varrho\;(\varrho\iota_1=\varrho\iota_2=\mathrm{id})$}}
  \put(197,53){\makebox(0,0){\scriptsize $h$}}
\end{picture}
\end{center}
\begin{proof}
For $I=\varnothing$ use $R$ with no labels. Otherwise take a rational
polynomial ring $P$ on independent translates indexed by $\Z$ of
$Y_i,A_{ip},B_{ip}$ for every slot and every retained prime (one $Y_i$
per slot). In the double chart duplicate just the auxiliary pairs.
Let $\sigma$ shift translates. For each $p$ map $P$ to $W(D_p)[1/p]$
by sending every unshifted variable to a Witt vector of indeterminates
and interpreting shifts by Witt Frobenius and its inverse. Here $D_p$
is the perfection of the polynomial ring in all these Witt components
over $\F_p$, subject only to
\[
 x_i A_{ip,0}+e_i B_{ip,0}=1,\qquad
 x_i=Y_{i,0},\quad e_i=Y_{i,1},
\]
for each pair indexed by this prime. Components are Witt coordinates,
so $\delta_pY_i\bmod p=e_i$. These are domains: on $x_i\ne0$ or
$e_i\ne0$ eliminate one variable per pair. All resulting product
charts are integral and have a common dense open. The reduced zero
fibre of each $x_i$ is integral by the same calculation.

Let $H\subset P$ consist of elements integral under all the maps.
It contains the integral variables, is stable under both shifts, and
$H/p^r\simeq W_r(D_p)$. Indeed the kernel is $p^rH$ by division
(other primes see a unit). The image modulo $p$ contains every Witt
component: for a variable $Z$ the reduction of $\delta_p^j Z$ is its
$j$-th component plus a polynomial in the preceding ones. This follows
inductively from $\delta_p(z+p^j u)-\delta_p(z)\equiv
p^{j-1}\sigma u\bmod p^j$ for $j>0$, using
$V^j[u]=p^j[\ph^{-j}u]$ in perfect Witt vectors. The iterates are
integral at all other primes. Inverse shifts give the perfection,
and successive subtraction and division by $p$ lift every truncated
vector. Thus $H$ is an arithmetic test. The $Y_i$ are regular
nonunits by rationalisation and primitive by the displayed relations.
Take precisely their free orbits. Inclusion and identification of the
auxiliary lists respect integrality by functoriality on Witt components.

Given a target, choose witnesses modulo each $p$ by primitivity and
lift them arbitrarily in the target ring. Each auxiliary has only one
prescribed residue. Send translates to the corresponding translates
of these lifts and of the given sections. The rational evaluation
takes $H$ into the target: at each $p$ it factors after completion
through the Witt map by the chosen coordinates, since the target
modulo $p$ is perfect. For an integer denominator $m$, divisibility
of the numerator by each $p^{v_p(m)}$ can be tested modulo that power
in the target before completion. This proves existence, and the same
argument combines any two choices in the double chart.

Put $C=H/Y_i$. Its rationalisation is polynomial. Since $x_i$ is
regular modulo $p$, $C$ has no integer torsion, so it is a domain.
We give details of normality because $C/p$ need not be reduced.
Its $p$-completion is $W(D_p)/(Y_i)$: the ideal is closed since
multiplication by $Y_i$ is injective modulo every $p^r$ by reduction
and induction. There $[x_i]=p\eta$ for a unit $\eta$, by the second
Witt component and primitivity. Every nonzero element of $D_p$ is
$x_i^r v$ with $r\in\Z[1/p]_{\ge0}$ and $v$ nonzero on the reduced
zero fibre. Indeed take a sufficiently large $p$-power and work in
a finite polynomial stage with the witness equations, where $x_i$
is prime and its order is finite. Adjoining remaining variables and
witnesses preserves the injection on zero fibres by the chart description.

Modulo $p$ in the completion, the nonzero leading terms therefore
have $0\le r<1$. Every nonzero element of the completion has the form
$p^n[x_i^r]v'$ with $v'$ nonzero on that reduced fibre: first remove
the largest power of $p$, lift the leading term and absorb the error
using $p=[x_i^r][x_i^{1-r}]/\eta$. The completion is $p$-torsion-free
by regularity modulo $p$. Hence the order $n+r$ adds on products
(the reduced fibre is integral) and satisfies the ultrametric inequality
by divisibility. In the $p$-inversion an integral element must have
nonnegative order by its monic equation, hence belongs to the completion.
A fraction integral over $C$ lies in $C\otimes\Q$ by polynomial
normality. Clear its integer denominator and check divisibility in
each completion as above. This proves normality of $C$.

Every finite \'etale cover of $C\otimes\Q$ comes from $\Q$ by finite
presentation, complex comparison for affine space and Galois descent.
Restriction from $C$ is fully faithful by normality (finite \'etale
algebras over a normal domain are integrally closed in their generic
fibres). To test inertia at $p$ put $F=\Q_p^{\rm nr}$ and
$F_\pi=\bigcup_j F(\pi^{1/p^j})$, with compatible roots, for $\pi=p$
and also $\pi=-2$ at two. Its completion $K_\pi$ is perfectoid:
the value group is nondiscrete and Frobenius is onto modulo $p$
by the Eisenstein basis and passage to the next root. Map $H$ to
$W(\cO_{K_\pi^\flat})$ by setting $Y_i=[\pi^\flat]-\pi$, the other
$Y$'s to one, and choosing witnesses as above. This evaluation only
uses integrality at $p$. The Witt untilting map $\theta$ kills $Y_i$,
giving $C\to\cO_{K_\pi}$. This valuation ring is strictly henselian,
so the cover splits there. The subgroup fixing $F_\pi$ fixes its
completion by continuity, hence acts trivially on the generic sheets.

The finite Galois extension of $F$ cut out by these sheets is contained
in each tower. Its degree is a power of $p$. If nontrivial, it contains
a cyclic degree-$p$ extension. At the first stage containing this
extension, the last radical step would then be Galois. For odd $p$
this forces $\mu_p$ in a tower of $p$-power degrees, impossible since
$[F(\mu_p):F]=p-1$. At two, if $F(\sqrt b)$ first appears at step
$j>1$, then $b/\pi^{1/2^{j-1}}$ is a square at the preceding step,
impossible by parity of the valuation. The two first quadratics
differ since $-1$ is not a square over $F$ by Eisenstein after translation.
Thus inertia acts trivially everywhere required. The arithmetic cover
extends over $R$ by normalisation and pulls back to the original cover
by full faithfulness. This proves (3).
\end{proof}

\begin{lemma}[K\"unneth for finite locally constant objects]\label{lem:product}
Products of topoi are taken over $\Set$. Let $m\ge1$.
\begin{enumerate}
\item The functor $\Fin_{\rm cont}(\Pi^m)\to\FLC(\bX_R^m)$ is an
equivalence. Here a transitive $\Pi^m$-set is a quotient of
$\prod_b\Pi/H_b$, with $H_b$ open normal, by a subgroup $G$ of
$\prod_b\Pi/H_b$. The functor sends it to the quotient by $G$ of
$\prod_b\mathrm{pr}_b^*P_b$, where $P_b\in\FLC(\bX_R)$ is the Galois object
of $\Pi/H_b$ given by Lemma~\ref{lem:classifier}.
\item Let $A_1,\dots,A_m$ be $R$-algebras such that each $\Spec A_b$ is
nonempty and connected and pullback induces $\FEt(R)\simeq\FEt(A_b)$. Then pullback along
$\prod_b\bX_{A_b}\to\bX_R^m$ is an equivalence on finite locally
constant objects. In particular $\prod_b\bX_{A_b}$ is connected.
\end{enumerate}
\end{lemma}
\begin{proof}
Use coherent bases closed under finite limits. The affine sites here
have finite covering families as a basis. For two factors the product
site has rectangles with covers generated one coordinate at a time:
a left exact continuous functor on it is determined by the two
restrictions, since rectangles are products. Covers of rectangles
refine to finite grids. Indeed finite trees of generating covers form
a pretopology by pullback and grafting. At a first branching in one
coordinate, refine the subtrees inductively and take a common
fibre-product refinement in the unchanged coordinate across the
finitely many branches. This also applies in coherent slices.

A map from a rectangle to a constant finite set is thus constant on
the cells of a covering grid. It factors through finite clopen
partitions of both factors. For each nonempty second chart the constants
agree on every nonempty first overlap (products of nonempty coherent
objects are nonempty, by points of their slices). Descend them to a
finite-valued function on the first factor and partition simultaneously
by all these functions. Repeat in the second coordinate. In particular
a product of connected factors is connected.

Trivialise a finite locally constant object on a grid $U_i\times V_j$
in $X\times Y$. On $U_i\times(V_j\times_Y V_k)$ the transition
bijections are finite-valued. By the partition argument, after
partitioning $U_i$ they depend only on the second variable. Their
cocycle descends too, since each retained first piece is nonempty.
Thus on $U_a\times Y$ the object comes from some $E_a$ on $Y$.
On a first overlap the comparison is locally constant with values
in the finite set $\mathrm{Isom}_Y(E_a,E_b)$: trivialise on a common
finite cover of $Y$, partition the first overlap for all comparison
maps, and descend their compatibilities. Connectedness of $X$ forces
one isomorphism type, as pieces of distinct types have empty overlap.
Choose one representative $E$. What remains is descent on $X$ of its
finite fibre by permutations commuting with the action from $Y$.
Equivalently the fibre has commuting continuous actions of both
groups. Conversely these data glue, and the same partition argument
with maps in place of bijections identifies morphisms. Iteration and
Lemma~\ref{lem:classifier} prove both assertions, naturally in the
pullback functors.
\end{proof}

\subsection{Finite systems on the opens}

\begin{lemma}\label{lem:entries}
Let $O\in\{\bY_I,\bU_I,\bV_I\}$ with its full subcategory $\Sel'$ of
admitted sources. A finite locally constant object of $O$ is equivalently
given by finite locally constant objects $M_c\in E_c$ at the identity
rows of $(c,\alpha)\in\Sel'$, together with coherent isomorphisms
$u^*M_c\cong M_{c'}$ for the arrows of $\Sel'$.
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:lax}, applied to the inner and to the outer diagram,
all comparisons of a finite locally constant object are invertible. For
$u:c\to c'$ use the inner comparison at $u$ followed by the inverse outer
comparison from the identity of $c'$. Coherence follows on triangles.
Conversely, put $r^*M_c$ at the entry $r$. Lemma~\ref{lem:lax} gives local
constancy for each fixed rank.
\end{proof}

\begin{theorem}\label{thm:fin}
Pullback along $\rho=(\rho_i):\bY_I\to\bX_R^I$
induces equivalences
\[
\Fin_{\rm cont}(\Pi^I)\xrightarrow{\ \sim\ }\FLC(\bY_I)
\xrightarrow{\ \sim\ }\FLC(\bU_I)\xrightarrow{\ \sim\ }\FLC(\bV_I).
\]
In particular every finite locally constant object on either open extends
uniquely, up to unique isomorphism, to the whole space. On the closed
stratum of prescribed repetitions for a partition of $I$, use one factor of
$\Pi$ per part. Restriction from $\bY_I$ then acts through the diagonal
$\Pi^{\text{parts}}\to\Pi^I$.
\end{theorem}

\begin{proof}
Fix a finite locally constant object $M$ on any of the three spaces.
By Lemmas~\ref{lem:freeorbit}, \ref{inp:free} and \ref{lem:product},
both $E_{a_I}$ and $E_{a_I^{(2)}}$ are connected, and
pullback from $\bX_R^I$ is an equivalence on their finite locally
constant objects. So $M_{a_I}\cong\rho^*N$ for some $N\in\Fin(\Pi^I)$,
unique up to unique isomorphism. Both free objects lie in $\bV_I$, so
this applies on every open. For $(c,\alpha)$ in the open, choose
$f:a_I\to(c,\alpha)$ and transport the identification by
Lemma~\ref{lem:entries}:
$M_c\cong f^*M_{a_I}\cong f^*\rho^*N\cong\rho^*N$. For a second arrow $g$,
factor $f=h\iota_1$, $g=h\iota_2$. On $a_I^{(2)}$ the two identifications
agree after applying $\varrho$, since $\varrho\iota_1=\varrho\iota_2$. The
locus where two maps of finite locally constant objects agree is clopen,
and $E_{a_I^{(2)}}$ is connected, so they agree. Hence the identification
at $c$ is independent of $f$. It is natural, because for an arrow out of
$c$ one may compose with $f$. Morphisms are treated in the same way. All
ranks are determined by the rank at $a_I$. This proves that $\rho^*$ is
essentially surjective and fully faithful on each of the three spaces,
compatibly with restriction. For the repetition strata, apply the
result to $I/{\sim}$ and use Proposition~\ref{prop:repetition}: repeated
slots carry the very same local ring.
\end{proof}

\subsection{Partial transports and returns}

\begin{theorem}\label{thm:transport}
\begin{enumerate}
\item The automorphisms $T_i$ of $\bY_I$ commute and preserve $\bV_I$.
(A single $T_i$ can leave $\bU_I$.) Every finite locally constant $M$ has
canonical commuting isomorphisms $\theta_i:M\cong T_i^*M$. Their product is
the total transport induced by the automorphisms $\sigma_c$.
\item Let $(c,\alpha)\in\Sel_I$ be a source with $\sigma_c^k\alpha(i)=\alpha(i)$ for
some $k>0$. Let $x$ be a point of $\bY_I$ at the identity entry of
$(c,\alpha)$, given by a model of $\mathbb T_c$ with $pK_{\alpha(i)}=0$ for
some $p\in\cP$. On the sheet
$\Hom_R(D,K_{\alpha(i)})$ of a finite \'etale $R$-algebra $D$ in slot $i$,
$\theta_i^{(k)}$ acts by $v\mapsto\Frob^k\circ v$, the $p^k$-th power. It
acts as the identity in the other slots.
\item Such points exist on $\bV_I$ at pairwise distinct primes
simultaneously. Take $H=R$, $\sigma=\mathrm{id}$ and $y_i=p_i\in\cP$
pairwise distinct. Then $K_{y_i}=\Fb_{p_i}$ and $t_{y_i}=(x\mapsto x^{p_i})$
form a model. At one prime with repeated slots the model lies on the
repetition locus.
\end{enumerate}
\end{theorem}

\begin{proof}
(1) The $T_i$ act on different slots and commute. The isomorphism
$t_i:\cK_i\cong T_i^*\cK_i$ is an isomorphism between the ring objects
classifying $\rho_i$ and $\rho_i T_i$. It gives a natural isomorphism
$\rho_iT_i\cong\rho_i$, while $\rho_jT_i=\rho_j$ for $j\ne i$. Hence
$\rho T_i\cong\rho$, and $\theta_i$ is defined on every $\rho^*N$. By
Theorem~\ref{thm:fin} this covers all finite locally constant objects,
independently of presentations. On $\rho^*N$ the $\theta_i$ act in different
factors of $\bX_R^I$, so they commute. Their product is induced by the
simultaneous isomorphism $t_{y}$ on all slots. This is the transport given
by the arrows $\sigma_c$, as one sees on the local rings.

(2) For $D$ finite \'etale over $R$, the sheaf of slot $i$ is the solution
set $\Hom_R(D,\cK_i)$, and $\theta_i$ is $v\mapsto t_iv$. At the point,
the law \eqref{eq:law}, which is imposed at the source because
$\sigma_c^k\alpha(i)=\alpha(i)$, together with $pK=0$ gives
$t^{(k)}_{\alpha(i)}(a)=a^{p^k}$. If $K_{\alpha(i)}$ is
a geometric residue field, this is the action of the $k$-th power of
arithmetic Frobenius on the fibre functor.

(3) The element $p_i$ is a regular nonunit of $R$. We have
$(p_i,p_i,\delta_{p_i}p_i)=(p_i,1-p_i^{p_i-1})=R$, and for $p\ne p_i$
already $(p,p_i)=R$. The field $\Fb_{p_i}$ satisfies the lifting rule. For
$p=p_i$, \eqref{eq:law} holds with equality, and for $p\ne p_i$ the ideal
$pK$ is all of $K$.
\end{proof}

\begin{figure}[ht]
\centering
\setlength{\unitlength}{1bp}
\begin{picture}(420,172)(0,0)
  \put(0,0){\includegraphics{figures/geom_position_topos.pdf}}
  \put(26,135){\makebox(0,0)[l]{\small $\bU_I$ {\scriptsize ($\alpha$ injective)}}}
  \put(195,164){\makebox(0,0){\scriptsize $W=\{y_i=y_j\}$}}
  \put(42,109){\makebox(0,0)[l]{\small $\bV_I$}}
  \put(42,94){\makebox(0,0)[l]{\scriptsize disjoint orbits}}
  \put(42,79){\makebox(0,0)[l]{\scriptsize $a_I, a_I^{(2)}\in\bV_I$}}
  \put(135,62){\makebox(0,0){\scriptsize $T_i$}}
  \put(232,102){\makebox(0,0)[l]{\small $\Delta_{ij}$}}
  \put(232,87){\makebox(0,0)[l]{\scriptsize $\alpha(i)=\alpha(j)$}}
  \put(232,73){\makebox(0,0)[l]{\scriptsize $\simeq\bY_{I/(i\sim j)}$}}
  \put(121,7){\makebox(0,0){\footnotesize Ambient position topos $\bY_I\simeq\bY_1\times_{\bB}\cdots\times_{\bB}\bY_1$}}
  \put(312,94){\makebox(0,0){\scriptsize $\FLC$}}
  \put(376,105){\makebox(0,0){\small $\Fin_{\cont}(\Pi^I)$}}
  \put(376,84){\makebox(0,0){\scriptsize $\Big\downarrow\scriptstyle\mathrm{res}_{\Delta_{ij}}$}}
  \put(376,62){\makebox(0,0){\small $\Fin_{\cont}(\Pi^{\mathrm{parts}})$}}
  \put(376,46){\makebox(0,0){\scriptsize diagonal action}}
\end{picture}
\caption{Stratification of the ringed position topos $\bY_I$ (Proposition~\ref{prop:repetition} and Theorems~\ref{thm:fin}--\ref{thm:transport}). The open subtopoi $\bV_I\subset\bU_I=\bY_I\setminus\Delta_{ij}\subset\bY_I$ all have finite locally constant category $\Fin_{\cont}(\Pi^I)$, proved via the free-chart descent diagram $a_I\rightrightarrows a_I^{(2)}\to(c,\alpha)$ (Lemma~\ref{inp:free}); the closed repetition wall $\Delta_{ij}$ (thick right edge) is the largest closed subtopos inside the equaliser collar $W=\{y_i=y_j\}$ and restricts covers to the diagonal action.}\label{fig:position}
\end{figure}

\begin{proposition}\label{prop:limits}
The hypotheses are used as follows.
\begin{enumerate}
\item The residue law \eqref{eq:law} is not used in Theorem~\ref{thm:fin}.
Without it a wrong transport is possible: for $R=\Z[1/23]$, $y=2$ and
$K_y=\Fb_2$, the choice $t_y=\mathrm{id}$ fixes all sheets of
$R[\zeta_{23}]$, whereas squaring moves them.
\item On a repetition an individual transport need not descend to the
smaller power. Take two copies of the fixed section $2$ and the cover
$R[\zeta_{23}]$ pulled back from slot $1$ or from slot $2$. These systems
are identical on the repetition. The first transport acts by squaring on
one of them and trivially on the other. Only the product over a part is
intrinsic.
\item The independence of the marked rings cannot be replaced by requiring
them to be residue rings of a single local point of the test. Two distinct
rational primes do not lie in a common proper ideal of $R$, so the example
in Theorem~\ref{thm:transport}(3) would disappear. Moreover, for
$H=\Q[X]\times\Q[X]$ with $\sigma$ exchanging the factors and $y=(X,X)$,
which is an admitted primitive section, there is no model at all. The
classifying topos at this supply is degenerate.
\item If the marked rings are deleted, so that every $E_d$ is $\Set$, the
same proof gives only constant finite systems on all three spaces.
\end{enumerate}
\end{proposition}

\begin{proof}
(1) and (2) are direct. The prime $2$ has order $11$ modulo $23$, so
squaring is nontrivial on $\mu_{23}$. (3) $H/(y)=\Q\times\Q$. A map to a
nonzero local ring kills exactly one of the two idempotents. Then $t_y$,
lying over the exchange, would have to kill the other, which is a
contradiction. The argument is internal, so the classifying topos is
trivial. (4) With $E_d=\Set$ the free chart is a point, and the argument
of Theorem~\ref{thm:fin} identifies every finite system with a constant
one.
\end{proof}

\begin{remark}[what is supplied]\label{rem:supplied}
The ringed geometry, namely the marked local rings, their linking under
the shift, and the residue law, is a hypothesis of the construction. It
is not derived from the test. Theorem~\ref{thm:fin} gives no scheme with
two different structure maps to $\Spec R$. It says nothing about
higher direct images or nonconstant coefficients of modification
families, and it does not identify a meromorphic closing with a
cohomological operator. A scheme-theoretic intersection of graphs, an
equality after specialisation, and repetition at the source are three
different notions. Only the last defines the closed locus of
Proposition~\ref{prop:repetition}.
\end{remark}

%======================================================================
\section{Fusion on a proper incidence space}\label{sec:fusion}
\secguide{Overview. Gluing symmetric powers of a modular curve along cylinders defined by Hecke correspondences produces a proper scheme $P$ (Figure~\ref{fig:incidence}) whose lowest interior cohomology is the Hecke-balanced tensor product $\bigotimes_{\cT}\Sym^{|R|}_{\cT}V$, without choosing eigenforms or projectors; restricting across a two-row collision recovers the rank-two Clebsch--Gordan exact sequence.}

In this section $k$ is a field of characteristic zero and $K$ a field of
$\ell$-adic coefficients of characteristic zero. Cohomology is \'etale
cohomology over $\bar k$ with coefficients in $K$. For a closed $Z$ in a
scheme $Y$ of finite type we write $H^*(Y,Z)=H^*(Y,j_!K)$, where $j$ is
the inclusion of $Y\setminus Z$. So $H^*(Y,Z)=H^*_c(Y\setminus Z)$ if $Y$ is
proper. We write $H^m_!=\im(H^m_c\to H^m)$.

\subsection{Data and statements}

Let $X/k$ be a smooth projective geometrically connected curve of genus
$g\ge1$ and $V=H^1(X_{\bar k},K)$. Let $\cG$ be a finite set of effective
correspondences $\Gamma_T\subset X\times X$ over $k$, each finite flat over
both factors. Write $T_*$ for the induced map on effective divisors and
$t\in\End(V)$ for the induced endomorphism (Lemma~\ref{lem:H1}). Assume:
\begin{enumerate}
\item[(H1)] the $K$-algebra $\cT\subset\End(V)$ generated by the $t$ is
commutative and \'etale over $K$;
\item[(H0)] there is an effective $k$-rational divisor $\Omega$ of degree
$c\ge1$ such that for each $T\in\cG$ the only effective divisor $E$ of
degree $c$ with $T_*E=T_*\Omega$ is $\Omega$.
\end{enumerate}

\begin{example}\label{ex:X0p}
Let $X=X_0(p)$ with $p$ prime and $g\ge1$, and $\Omega=[\infty]+[0]$. Use
finitely many $T_\ell$ ($\ell\ne p$) that generate the Hecke algebra. All
forms of level $p$ and weight $2$ are new and strong multiplicity one holds,
so (H1) holds and $V$ is free of rank two over $\cT$. Each $T_\ell$ fixes
the cuspidal divisor with multiplicity $\ell+1$ and maps noncuspidal
points to noncuspidal divisors, so (H0) holds. No cusp is chosen.
\end{example}

Put $M=\Omega+\sum_{T\in\cG}T_*\Omega+r\Omega$ with $r\ge0$, and $n=\deg M$.
Put $B=\Sym^cX$ and $S=\Sym^nX$, and define $a_T(E)=T_*E+(M-T_*\Omega)$ and
$b(E)=E+(M-\Omega)$, both maps $B\to S$. By (H0),
$a_T^{-1}(M)=\{\Omega\}=b^{-1}(M)$.

Fix $m\ge1$, a connected graph $\Lambda$ on $\{1,\dots,m\}$ and a partition
$\rho$ of $\{1,\dots,m\}$ into \emph{rows}. Put $P_0=S^m$,
$A=\bigcup_i\{y_i=M\}$, and $D_\rho=A\cup\bigcup\Delta_{kl}$, the union
over pairs $k\ne l$ in a common row. For every edge $e=\{i,j\}$ of
$\Lambda$ and $T\in\cG$, let $f_{e,0},f_{e,\infty}:Q=B^m\to S^m$ use $a_T$ in
coordinate $i$ (respectively $j$) and $b$ elsewhere. Glue the cylinder
$C_e=Q\times\PP^1$ to $P_0$ along $f_{e,0}$ on $Q\times\{0\}$ and $f_{e,\infty}$ on
$Q\times\{\infty\}$. Here $Z'=\coprod_eQ\times\{0,\infty\}\to\coprod_eC_e$ is a
closed immersion and $Z'\to P_0$ is finite. All schemes involved are
projective, so every finite set of points lies in an affine open. By
\cite[Prop.~37.67.3, Tag 0E25]{Stacks} the pushout $P$ exists in the
category of schemes, $P_0\to P$ is a closed immersion, and
$\coprod_eC_e\to P$ is integral. $P$ is separated by
\cite[Lemma~37.67.4]{Stacks}. It is proper over $k$: it is of finite type,
being glued from finite type algebras along a surjection and a finite
map, and it receives a surjection from the proper scheme
$P_0\sqcup\coprod_eC_e$. By \cite[Lemma~81.7.1, Tag 0EDP]{Stacks} it is also
the pushout in algebraic spaces. Let $A'=\bigcup_k\{E_k=\Omega\}
\subset Q$, $D^+_\rho=D_\rho\cup\bigcup_e\im(A'\times\PP^1)$ and
$W_\rho=P\setminus D^+_\rho$.

Let $\mathrm{RowSym}_\rho\subset V^{\otimes m}$ be the tensors invariant under
plain permutation of factors within each row, and $E_\Lambda$ the subspace
on which $t^{(i)}=t^{(j)}$ for every edge and every $T$.

\begin{theorem}\label{thm:incidence}
Assume (H0), (H1) and $n\ge\max(2,(m+1)/2)$. Then $H^q_!(W_\rho)=0$ for
$q<m$, and restriction to the vertex $P_0$ gives a Galois-equivariant
isomorphism
\[
H^m_!(W_\rho)\cong E_\Lambda\cap\mathrm{RowSym}_\rho\cong
\bigotimes_{R\in\rho,\ \cT}\Sym^{|R|}_{\cT}V .
\]
The isomorphism is independent of $\Lambda$, $r$ and the generating set
$\cG$.
\end{theorem}

\begin{theorem}[fusion]\label{thm:fusion}
In addition, let $\rho$ have two rows $R_1,R_2$ of sizes $r_1,r_2\ge1$,
let $\rho'$ be the single row, and assume every eigenspace $V_\lambda$ of
$\cT$ (after splitting) has dimension two. Fix $k_0\in R_1$ and $l_0\in
R_2$. Then $W_{\rho'}\subset W_\rho$ is open. Let $\mathrm{res}$ be the
composite of $H^m_!(W_\rho)\hookrightarrow H^m(P,A^+)$
(Proposition~\ref{prop:base}), restriction to the vertex
$H^m(P_0,A)=V^{\otimes m}$, and restriction to the collision locus
\[
H^m(P_0,A)\to H^m(\Delta_{k_0l_0},\Delta_{k_0l_0}\cap A)\cong
H^m(S^{m-1},A_{m-1}),\qquad \Delta_{k_0l_0}\cong S^{m-1},
\]
where $A_{m-1}=\bigcup_i\{y_i=M\}\subset S^{m-1}$. Its image lies in the
K\"unneth summand $H^2(S,M)\otimes V^{\otimes(m-2)}$, and $\mathrm{res}$ gives
an exact sequence
\[
0\to H^m_!(W_{\rho'})\to H^m_!(W_\rho)\to\bigoplus_\lambda
\det V_\lambda\otimes\Sym^{r_1-1}V_\lambda\otimes\Sym^{r_2-1}V_\lambda\to0,
\]
which is the rank-two Clebsch--Gordan decomposition on each
eigenspace. The first map is induced by extension by zero. The third term
is the image of $\mathrm{res}$, identified through the cup product
$\wedge^2V\hookrightarrow H^2(S,M)$ on the factors $k_0,l_0$.
\end{theorem}

\begin{proposition}\label{prop:bound}
Let $U\subset X^2$ be a dense open and $U'\to U$ a dominant generically
finite morphism from a smooth variety. Then $\dim H^2_!(U'_{\bar k})\ge
2g^2$. For $g\ge2$ this exceeds $\dim\bigoplus_\lambda\Sym^2V_\lambda=3g$
when $X=X_0(p)$. Thus no such smooth source realises the balanced
symmetric square in this example.
\end{proposition}

\begin{figure}[ht]
\centering
\setlength{\unitlength}{1bp}
\begin{picture}(420,180)(0,0)
  \put(0,0){\includegraphics{figures/geom_incidence.pdf}}
  \put(210,166){\makebox(0,0){\small Cylinder $C_e = Q\times\PP^1$ \scriptsize (edge $e=\{i,j\}\in\Lambda$, $T\in\cG$)}}
  \put(210,85){\makebox(0,0){\scriptsize $t^{(i)}=t^{(j)}$ on $H^m(P,A^+)$}}
  \put(72,96){\makebox(0,0)[r]{\footnotesize $f_{e,0}$}}
  \put(72,84){\makebox(0,0)[r]{\scriptsize ($a_T$ in slot $i$)}}
  \put(348,96){\makebox(0,0)[l]{\footnotesize $f_{e,\infty}$}}
  \put(348,84){\makebox(0,0)[l]{\scriptsize ($a_T$ in slot $j$)}}
  \put(122,46){\makebox(0,0){\scriptsize $Q\times\{0\}$}}
  \put(298,46){\makebox(0,0){\scriptsize $Q\times\{\infty\}$}}
  \put(226,42){\makebox(0,0){\scriptsize $\Delta_{k_0l_0}$}}
  \put(180,8){\makebox(0,0){\small Vertex $P_0 = (\Sym^n X)^m$}}
\end{picture}
\caption{Geometry of the proper incidence pushout $P$ (Theorems~\ref{thm:incidence} and~\ref{thm:fusion}). Each Hecke cylinder $C_e=Q\times\PP^1$ attaches to the vertex $P_0=S^m$ along $f_{e,0}$ and $f_{e,\infty}$, forcing $t^{(i)}=t^{(j)}$ in Mayer--Vietoris; restricting from $W_\rho$ to the collision diagonal $\Delta_{k_0l_0}$ yields the Clebsch--Gordan quotient via $\wedge^2 V\hookrightarrow H^2(S,M)$.}\label{fig:incidence}
\end{figure}

\subsection{Proofs}

\begin{lemma}\label{lem:H1}
For $N\ge1$ identify $H^1(\Sym^NX)$ with $V$ through the summation map to
the Jacobian. Then $b^*=\mathrm{id}$, $a_T^*=t$, and the quotient map
$q:X^N\to\Sym^NX$ satisfies $q^*v=\sum_i\mathrm{pr}_i^*v$.
\end{lemma}

\begin{proof}
For $N\ge1$ the summation map $\Sym^NX\to\mathrm{Pic}^N\cong J$ is the
Albanese map and induces an isomorphism on $H^1$. The map $b$ covers a
translation, and $a_T$ covers the endomorphism induced by $T_*$ followed by
a translation. Translations act trivially on $H^1$.
\end{proof}

\begin{lemma}\label{lem:cup}
For $N\ge2$ the kernel of cup product $V\otimes V\to H^2(\Sym^NX)$ is the
set of symmetric tensors, and cup product is injective on $\wedge^2V$.
\end{lemma}

\begin{proof}
Compute in $H^2(X^N)$, where $q^*$ is injective. For $x=\sum v_a\otimes w_a$,
the component of $q^*(\sum v_a\cup w_a)$ in the K\"unneth summand
$H^1\otimes H^1$ of a pair $i<j$ is $x-\tau x$, with $\tau$ the flip. Such a
pair exists since $N\ge2$. If $\tau x=x$, graded commutativity gives
$\sum v_a\cup w_a=-\sum v_a\cup w_a=0$.
\end{proof}

\begin{lemma}\label{lem:MV}
For closed $\Sigma\subset P$ with preimages $\Sigma_0,\Sigma_C,\Sigma_Z$ in $P_0$,
$C=\coprod C_e$ and $Z'=\coprod_eQ\times\{0,\infty\}$, there is a long exact
sequence
\[
\cdots\to H^{q-1}(Z',\Sigma_Z)\to H^q(P,\Sigma)\to H^q(P_0,\Sigma_0)\oplus
H^q(C,\Sigma_C)\to H^q(Z',\Sigma_Z)\to\cdots.
\]
\end{lemma}

\begin{proof}
The sequence
$0\to j_!K\to\pi_{0*}j_{0!}K\oplus\pi_{C*}j_{C!}K\to\pi_{Z*}j_{Z!}K\to0$ is
exact, as one checks on geometric stalks using finiteness of the
$\pi$'s. Finite pushforward is exact.
\end{proof}

\begin{proposition}\label{prop:base}
Put $A^+=A\cup\bigcup_e\im(A'\times\PP^1)$. Then $H^q(P,A^+)=0$ for $q<m$,
and restriction to the vertex identifies $H^m(P,A^+)$ with
$E_\Lambda\subset V^{\otimes m}=H^m(P_0,A)$.
\end{proposition}

\begin{proof}
By K\"unneth for compact supports, $H^*(S^m,A)=H^*(S,M)^{\otimes m}$, with
$H^0(S,M)=0$ and $H^1(S,M)=V$. The same holds for $(Q,A')$, and
$H^*(C_e,A'\times\PP^1)=H^*(Q,A')\otimes H^*(\PP^1)$. In
Lemma~\ref{lem:MV} all groups below degree $m$ vanish, and so does
$H^{m-1}(Z',A'\times\{0,\infty\})$. Hence $H^m(P,A^+)$ is the kernel of
$(u,(c_e))\mapsto(c_e-f_{e,0}^*u,\ c_e-f_{e,\infty}^*u)$. By
Lemma~\ref{lem:H1}, $f_{e,0}^*=t^{(i)}$ and $f_{e,\infty}^*=t^{(j)}$.
\end{proof}

\begin{lemma}\label{lem:E}
Under (H1), $E_\Lambda$ is independent of the connected graph $\Lambda$ and of
the generating set. After splitting $\cT$,
$E_\Lambda=\bigoplus_\lambda V_\lambda^{\otimes m}$.
\end{lemma}

\begin{proof}
Operators in different factors commute, so the condition for generators
implies it for products. Connectedness gives it for all pairs. After
splitting, the joint eigencomponents $V_{\lambda_1}\otimes\cdots\otimes
V_{\lambda_m}$ satisfy it if and only if all $\lambda_i$ are equal. Galois
descent handles the unsplit case.
\end{proof}

\begin{lemma}\label{lem:diag}
Let $n\ge2$. The image of $H^m(S^m,D_\rho)\to H^m(S^m,A)=V^{\otimes m}$ is
$\mathrm{RowSym}_\rho$.
\end{lemma}

\begin{proof}
Put $Y=S\setminus\{M\}$ and let $\Delta$ be the union of the same-row
diagonals in $Y^m$. The map is $H^m_c(Y^m\setminus\Delta)\to H^m_c(Y^m)$,
followed by restriction to $H^m_c(\Delta)$. On the K\"unneth summand
$V^{\otimes m}$, restriction to $\Delta_{kl}$ is, up to sign, cup product of
factors $k,l$. By Lemma~\ref{lem:cup}, vanishing forces symmetry under
the plain transposition. Conversely, a plain row-symmetric tensor
transforms under the geometric action of the row symmetric group $G$ by
the sign character. The sign-isotypic part of $H^*_c(\Delta)$ vanishes.
Indeed it is $H^*_c(\Delta/G,(\varpi_*K)^{\rm sgn})$, and every stabiliser
contains a transposition, so the sheaf is zero.
\end{proof}

\begin{lemma}\label{lem:cyl}
Let $Q$ be of finite type with closed $A'\subset F_0,F_\infty$, $C=Q\times\PP^1$
and $D_C=A'\times\PP^1\cup F_0\times\{0\}\cup F_\infty\times\{\infty\}$. A pair
$(\alpha_0,\alpha_\infty)\in H^m(Q,F_0)\oplus H^m(Q,F_\infty)$ is the restriction of a
class in $H^m(C,D_C)$ if and only if $\alpha_0,\alpha_\infty$ have the same image
$\alpha\in H^m(Q,A')$.
\end{lemma}

\begin{proof}
Necessity: on $H^*(C,A'\times\PP^1)=H^*(Q,A')\otimes H^*(\PP^1)$ the two
fibre restrictions agree. Sufficiency: $\mathrm{pr}^*\alpha$ dies in both
$H^m(F_\bullet,A')$, so it lifts to some $c_1\in H^m(C,D_C)$ by the sequence of the
triple $(C,D_C,A'\times\PP^1)$, together with
$H^*(D_C,A'\times\PP^1)=H^*(F_0,A')\oplus H^*(F_\infty,A')$. The differences
between the fibre restrictions of $c_1$ and the $\alpha_\bullet$ are images of
classes $\gamma_\bullet\in H^{m-1}(F_\bullet,A')$ under the connecting maps. Subtract
their image $\delta(\gamma_0,\gamma_\infty)$.
\end{proof}

\begin{lemma}\label{lem:purity}
If $m\le2n-1$, then $V^{\otimes m}=H^m(S^m,A)\to H^m(S^m\setminus D_\rho)$ is
injective.
\end{lemma}

\begin{proof}
Factor the map as $H^m_c(Y^m)\to H^m(Y^m)\to H^m(Y^m\setminus\Delta)$. The
first map is injective on the degree-$(1,\dots,1)$ part, since
$H^1_c(Y)\to H^1(Y)$ is. The components of $\Delta$ have codimension $n$, so
semi-purity gives $H^q_\Delta(Y^m)=0$ for $q<2n$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:incidence}]
Properness of $P$ and restriction to the vertex $P_0$ give the commutative
detection diagram
\[
\begin{array}{ccccc}
H^m_c(W)=H^m(P,D^+) & \xrightarrow{\;\;\beta\;\;} & H^m(P,A^+) & \longrightarrow & H^m(W) \\[4pt]
& & \Big\downarrow\scriptstyle\text{Prop.~\ref{prop:base}} & & \Big\downarrow\scriptstyle\text{res}_{P_0\cap W} \\[6pt]
& & V^{\otimes m}=H^m(P_0,A) & \xhookrightarrow{\;\text{Lem.~\ref{lem:purity}}\;} & H^m(S^m\setminus D_\rho).
\end{array}
\]
By
Proposition~\ref{prop:base} and Lemma~\ref{lem:diag}, the image of $\beta$
lies in $E_\Lambda\cap\mathrm{RowSym}_\rho$. Conversely, given $u$ there, lift
it to $\tilde u\in H^m(P_0,D_\rho)$. Use Lemma~\ref{lem:cyl} to find
classes on the cylinders restricting to $f_{e,\bullet}^*\tilde u$, and glue by
Lemma~\ref{lem:MV}. Only middle exactness is used, so no vanishing at the
endpoints is needed. In degrees $q<m$ the map factors through
$H^q(P,A^+)=0$. Detection: the composite of $H^m(P,A^+)\to H^m(W)$ with
restriction to $P_0\cap W$ equals vertex restriction followed by the map
of Lemma~\ref{lem:purity}. This is injective, since $m\le 2n-1$. The
decomposition follows from Lemma~\ref{lem:E}, using that in characteristic
zero row-invariant tensors are row-symmetric powers.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:fusion}]
Both $H^m_!$ groups inject into $H^m(P,A^+)$ through the images of
$\beta$, which are $E_\Lambda\cap\Sym$ and $E_\Lambda\cap\mathrm{RowSym}_\rho$. This
gives the first map and its injectivity. Restriction along
$\Delta_{k_0l_0}\cong S^{m-1}$ is $\cup_{k_0l_0}\otimes\mathrm{id}$ on the degree-$m$
part. By Lemma~\ref{lem:cup}, cup product factors through $\wedge^2V$
injectively, and on $V_\lambda^{\otimes m}$ it lands in
$\det V_\lambda\otimes\Sym^{r_1-1}V_\lambda\otimes\Sym^{r_2-1}V_\lambda$. Its kernel on
$\mathrm{RowSym}_\rho$ consists of the tensors fixed also by $(k_0l_0)$. The
transposition and the two row groups generate $S_m$, so the kernel is the
fully symmetric part. Surjectivity follows by counting dimensions:
$(r_1+1)(r_2+1)-(r_1+r_2+1)=r_1r_2$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:bound}]
Descend the finite type data to a finitely generated field over $\Q$,
embed it in $\mathbf C$ and use comparison and invariance under
algebraically closed extension. Shrink $U$ to $U^\circ$ over which
$U'\to U$ is finite \'etale of degree $\delta$, and let $Z=X^2\setminus U^\circ$,
of dimension at most one. Restriction $H^2(X^2)\to H^2(Z)$ kills
$\Theta=H^{2,0}\oplus H^{0,2}$, of dimension $2g^2$. So every $\omega\in\Theta$ lifts
to some $\alpha_\omega\in H^2_c(U^\circ)$. Pull it back and extend by zero to get
$c_\omega\in H^2_c(U')$. Then $\int c_\omega\cup\im(c_{\omega'})=\delta\int_{X^2}\omega\cup\omega'$.
This pairing is nondegenerate on $\Theta$, so the images of the $c_\omega$ in
$H^2_!(U')$ are linearly independent.
\end{proof}

\begin{remark}[limits]\label{rem:fusionlimits}
Only $\Gal(\bar k/k)$ acts, diagonally. Row-wise actions of
$\Gal(\bar k/k)^\rho$ on $H^m_!(W_\rho)$ can be defined through the K\"unneth
decomposition of the vertex. They are not induced by automorphisms of
$W_\rho$, and the resulting excursion data merely return the Galois
representations $V_\lambda$ that were the input. The Hecke equalities enter as
geometric input through the cylinders. They are not derived from
modifications. No map from a moduli space of closings to $P$ is
constructed.
\end{remark}

%======================================================================
\section{Closings: effective descent and the comparison obstruction}\label{sec:closings}
\secguide{Overview. For rank-two polynomial closings with supplied local crystalline references, retaining comparison witnesses yields an arithmetic fpqc stack $\cF$, whereas requiring only existence of witnesses yields a prestack $\cS\hookrightarrow\cL\simeq[\cF/\cA]$ whose stackification adds objects already over $\Z_5$, governed by a torsor under the reference automorphism sheaf $\cA$.}

We isolate the descent statement in a simplified but precise form: one
leg, one block, rank two, coefficients $\Z_p$, and arrows without
relative powers. The comparison uses a supplied integral reference at
each prime; here it is an input, not derived from the closing. A finer
compatibility condition on predecessor jets is not treated.

\subsection{The site}

\begin{definition}\label{def:closingsite}
A \emph{marked test} is $(T,\sigma,y)$, where $(T,\sigma)$ is an arithmetic test
(Definition~\ref{def:test}) and $y$ is a primitive section. An arrow
$(T,\sigma,y)\to(T',\sigma',y')$ is an equivariant $R$-algebra map $u$ with
$u(y)=y'$. This keeps the polynomial variable fixed under pullback.
A \emph{cover} is an arrow that is faithfully flat. No
finiteness is imposed. This is the \emph{arithmetic fpqc topology}.
\end{definition}

We work in a larger universe for sheaves on the site of
$\mathbb U$-small tests. We construct the stack $\cL$ directly, without
invoking a general stackification construction. A stackification, if it exists,
is unique up to equivalence and is characterised by full faithfulness
and local essential surjectivity.

Covers are stable under composition and under pushout
$T'\mapsto U\otimes_TT'$ with $\sigma\otimes\sigma'$. Faithful flatness preserves
torsion-freeness and primitivity, and the Frobenius congruence holds on
tensor generators. Double and triple intersections are tensor squares and
cubes.

For $p\in\cP$ the ring $T/p$ is perfect, because $\sigma$ induces the Frobenius
and is bijective. The $p$-adic completion $\widehat T_p$ is a strict $p$-ring
with residue ring $T/p$, so $\widehat T_p\cong W(T/p)$ canonically, and
$\sigma$ corresponds to the Witt vector Frobenius $\ph$ \cite[II, \S5]{SerreLF}.
Put
\[
B_{p,n}(T)=W_n(T/p)/([\bar x]:x\in yT),\qquad B_p(T)=\varprojlim_nB_{p,n}(T),
\]
with $\ph$ induced by the Witt Frobenius. The composite
$T\to\widehat T_p\cong W(T/p)\to B_p(T)$ intertwines $\sigma$ and $\ph$.

\begin{lemma}\label{lem:witt}
Let $T\to U$ be a cover. For every $n$, $B_{p,n}(T)\to B_{p,n}(U)$ is
faithfully flat, and $B_{p,n}(U)\otimes_{B_{p,n}(T)}B_{p,n}(U)\cong
B_{p,n}(U\otimes_TU)$, and similarly for triple products.
\end{lemma}

\begin{proof}
Put $A=T/p$ and $A'=U/p$. These are perfect, and $A\to A'$ is faithfully
flat. Tensor products of perfect $A$-algebras are perfect. Over
$W=W_n(A)$ the complex $W\xrightarrow{p}W\xrightarrow{p^{n-1}}W\xrightarrow{p}\cdots$
resolves $W/p=A$ (Witt digits), and it stays exact after tensoring with
$W'=W_n(A')$. Hence $A\otimes^{\mathbf L}_WW'\simeq A'$. Filtering a $W$-module
by powers of $p$ gives flatness, and faithfulness holds modulo the nilpotent
ideal $(p)$. The map $W'\otimes_WW'\to W_n(A'\otimes_AA')$ is an isomorphism
on the graded pieces of the $p$-adic filtration, since modulo $p$ it is the
identity; iterate. The Teichm\"uller ideal of $y$ extends to that of $u(y)$,
which generates the same ideal, so the statements pass to $B_{p,n}$.
\end{proof}

\subsection{Closings and comparisons}

Fix $w\ge1$. For each $p\in\cP$ fix a \emph{reference}: a free
$\Z_p$-module $D_p$ of rank two, an endomorphism $F_p$ with
$\det F_p\in(-p)^w\Z_p^\times$, and a line $K_{0,p}\subset D_p$ (a direct
summand).

\begin{definition}\label{def:closing}
A \emph{closing} on $(T,\sigma,y)$ is a pair $(E,P)$. Here $E$ is a
projective $T$-module of rank two, and $P\in\Hom_{T[X]}(\sigma^*E[X],E[X])$
is a polynomial of degree at most $w$ in $X$ with
$\det P=(X-y)^w\gamma$ for an isomorphism $\gamma:\det\sigma^*E\cong\det E$.
We also require that $P(y)$ have rank exactly one at every point of
$\Spec T/(y)$. The \emph{cut} is $Q=P(0):\sigma^*E\to E$, and the \emph{source
line} is $K=\ker P(y)\subset\sigma^*E\otimes T/(y)$. An isomorphism
$(E,P)\to(E',P')$ is an isomorphism $G:E\to E'$ with $GP=P'\sigma^*G$.
Pullback is base change. Write $\cU(T)$ for this groupoid.
\end{definition}

\begin{definition}\label{def:witness}
A \emph{witness} for $(E,P)$ is a family $(h_p)_{p\in\cP}$ of isomorphisms
$h_p:E\otimes_TB_p(T)\cong D_p\otimes_{\Z_p}B_p(T)$ with
\[
h_p\circ Q=F_p\circ\ph^*h_p,
\]
as maps $\ph^*(E_{B_p})=(\sigma^*E)_{B_p}\to D_{p,B_p}$. In the \emph{line
version} we also require $(\ph^*h_p)(K)=K_{0,p}$ over $B_p(T)/(y)$. Let
$\Obs_P(T')$ be the set of witnesses after base change to $T'$. Define the
groupoids:
\begin{itemize}
\item $\cF$: closings with a chosen witness; arrows are isomorphisms $G$
with $h'_pG=h_p$;
\item $\cS\subset\cU$: closings with $\Obs_P(T)\ne\varnothing$ (full
subgroupoid);
\item $\cL\subset\cU$: closings with $\Obs_P$ locally nonempty for the
arithmetic fpqc topology (full subgroupoid).
\end{itemize}
\end{definition}

If $T/p=0$ then $B_p(T)=0$ and the condition at $p$ is empty.

\begin{proposition}\label{prop:Ustack}
$\cU$ is a stack for the arithmetic fpqc topology. The automorphisms of
$(E,P)$ are the $G\in\Aut(E)$ with $GP=P\sigma^*G$.
\end{proposition}

\begin{proof}
Descent of quasi-coherent modules and of their maps along faithfully flat
ring maps \cite[Prop.~35.5.2, Tag 023T]{Stacks} descends $E$ and $P$. Finite projectivity
of rank two, the identity for $\det P$ and the rank condition on $P(y)$
are all detected after faithfully flat base change. The shift commutes
with the projections, so descent of a map from the shifted module is
ordinary descent with a specified source.
\end{proof}

\begin{theorem}\label{thm:descent}
In both versions:
\begin{enumerate}
\item $\cF$ is a stack: descent data, with isomorphisms on double
overlaps satisfying the cocycle condition on triple overlaps, are
effective.
\item $\cS$ is a prestack, and $\cL$ is a stack. The inclusion $\cS\to\cL$
is fully faithful and locally essentially surjective, so
$\cS^\#\simeq\cL$, where $\#$ denotes stackification. The forgetful map
$\cF\to\cL$ is locally essentially surjective, and its fibres are the
sheaves $\Obs_P$.
\item Stackification identifies no two inequivalent objects of $\cS(T)$
and does not enlarge their automorphism groups. It can add objects
(Example~\ref{ex:sign}), so $\cS$ need not be a stack.
\end{enumerate}
\end{theorem}

\begin{proof}
(1) Descend the underlying closing by Proposition~\ref{prop:Ustack}.
The two pullbacks of the witnesses agree on the double overlap. At each
finite level, Lemma~\ref{lem:witt} descends $h_p\bmod B_{p,n}$ and its
inverse. Uniqueness makes the reductions compatible, and the limit gives
$h_p$ over $B_p(T)$, because the modules are summands of finite free
modules. The semilinear equation and the line condition are equalities
at finite precision, detected by faithfully flat base change. Indeed in
$W(T/p)$ write $y=[\bar y]+pz$. Then $\bar z^p=\delta_p y\bmod p$
so $z$ is a unit modulo $(p,[\bar y])$ by primitivity. In $B_p(T)$
this gives $(y)=(p)$ and $B_p(T)/(y)=B_{p,1}(T)$. Indeed
$\sum p^j[a_j]$ is in $[\bar y]W(T/p)$ precisely when every
$a_j\in(\bar y)$ by multiplicativity of Teichm\"uller lifts. Thus the
ideal is closed. Compatible quotient classes lift successively to
compatible truncated vectors since the transition maps on the ideals
are onto. Hence $B_p(T)=W(T/p)/([\bar y])$, giving the assertion.
Arrows descend in the same way.

(2) $\cS$ has sheaves of isomorphisms, because $\cU$ does. A descent
datum in $\cL$ descends in $\cU$, and local nonemptiness of $\Obs$ passes
to the descended object by composing covers, so $\cL$ is a stack. The
morphism sheaves of the prestack $\cS$ are already sheaves, and the
inclusion $\cS\to\cL$ is fully faithful with every object of $\cL$ locally
in its image. These are the conditions that determine a stackification
up to unique $2$-isomorphism \cite[Lemma~8.9.1, Tag 02ZP]{Stacks}, and
$\cL$ has the universal property of \cite[Lemma~8.9.2, Tag 0436]{Stacks}.
No general existence theorem is used. The fibre of
$\cF\to\cL$ over $P$ is the discrete sheaf $\Obs_P$.

(3) Full faithfulness is by construction. If for the data of Example~\ref{ex:sign} $\cS$ were a stack, the
descent datum of Example~\ref{ex:sign} would be effective inside $\cS$,
which is false.
\end{proof}

\begin{example}[the opposite sign]\label{ex:sign}
Let $p=5\notin S$, $w=1$ and $T=\Z_5$ with $\sigma=\mathrm{id}$ and $y=5$.
This is a marked test: $\Z_5/q=0$ for $q\ne5$, Frobenius is the identity
on $\F_5$, and $(5,5,\delta_5(5))=(5,1-5^4)=\Z_5$. Here
$B_5(T)=W(\F_5)=\Z_5$ with $\ph=\mathrm{id}$, and $B_q(T)=0$ for $q\ne5$. Put
\begin{gather*}
\beta=\mat{1&1\\1&0},\qquad P(X)=\beta\,\diag(1,X-5)=\mat{1&X-5\\1&0},\\
F_5=Q=P(0)=\mat{1&-5\\1&0},
\end{gather*}
with $D_5=\Z_5^2$ and $K_{0,5}=\Z_5e_2$. Then $\det P=-(X-5)$, $P(5)$ has
rank one with kernel $\Z_5e_2$, $\det F_5=5$ and $\tr F_5=1$. The closing
$P$ is in $\cS(T)$ with witness $h=\mathrm{id}$.

Now consider $-P$. It is a closing with the same source line. A witness
over $T$ would be $h\in\GL_2(\Z_5)$ with $h(-F_5)h^{-1}=F_5$, which is
impossible since $\tr(-F_5)=-1\ne1$. So $-P\notin\cS(T)$. Let
$U=W(\F_{25})$ with its Frobenius $\ph$. Then $T\to U$ is a cover. Choose
$\beta_0\in\F_{25}^\times$ with $\beta_0^5=-\beta_0$, which exists because
$\F_{25}^\times$ is cyclic of order $24$. Then $b=[\beta_0]$ satisfies
$\ph(b)=-b$. Hence $h=b\cdot\mathrm{id}$ satisfies $h(-F_5)=-bF_5=F_5\ph(h)$
and preserves the line. So $-P\in\cL(T)\setminus\cS(T)$. The canonical descent
datum of $(-P)_U$ is a descent datum in $\cS$ that is not effective in
$\cS$. Under $U\otimes_TU\cong U\times U$, $a\otimes a'\mapsto(aa',a\ph(a'))$, the
two pullbacks of $b$ have ratio $(1,-1)$, summarized by the \v{C}ech descent
diagram for $-P$:
\[
\begin{array}{ccccc}
T=\Z_5 & \xrightarrow{\;\text{fpqc cover}\;} & U=W(\F_{25}) & \rightrightarrows & U\otimes_T U \cong U\times U \\[5pt]
\scriptstyle\Obs_{-P}(T)=\varnothing & & \scriptstyle h=[\beta_0]\cdot\mathrm{id}\;\in\;\Obs_{-P}(U) & & \scriptstyle\text{ratio } (1,-1)\;\in\;\cA(U\otimes_T U).
\end{array}
\]
So the local witnesses cannot be glued.
\end{example}

\subsection{The obstruction as a torsor}

Let $\cA(T')$ be the group of families $(g_p)$ with
$g_p\in\GL(D_p\otimes B_p(T'))$, $g_pF_p=F_p\ph^*g_p$, and in the line version
also $(\ph^*g_p)K_{0,p}=K_{0,p}$ over $B_p(T')/(y)$. By Lemma~\ref{lem:witt} this is a sheaf of
groups, and it acts on $\Obs_P$ by postcomposition.

\begin{proposition}\label{prop:torsor}
For $P\in\cL(T)$ the sheaf $\Obs_P$ is an $\cA$-torsor. Its class
$\mathrm{ob}(P)\in\check H^1(T,\cA)$ vanishes if and only if $P\in\cS(T)$.
Moreover $\cL\simeq[\cF/\cA]$, the stack quotient of $\cF$ by changing the
witnesses.
\end{proposition}

\begin{proof}
If $h,h'$ are witnesses then $g=h'h^{-1}$ satisfies
$gF_p\ph^*h=gh\,Q=h'Q=F_p\ph^*h'$, so $gF_p=F_p\ph^*g$. The line condition is
preserved, so the action is simply transitive where $\Obs_P$ is nonempty,
and $\Obs_P$ is locally nonempty by definition of $\cL$. A torsor is trivial
if and only if it has a global section. The last statement holds because
$\cF\to\cL$ is locally surjective on objects, and
$\cF\times_\cL\cF\simeq\cA\times\cF$ by the ratio computation.
\end{proof}

The group $\cA$ is the automorphism group of the \emph{reference}. It is
not the automorphism group of the closing. Together, Theorem~\ref{thm:descent},
Example~\ref{ex:sign}, and Proposition~\ref{prop:torsor} fit into the diagram
\[
\cF
\xrightarrow[\;\text{loc.\ ess.\ surj.}\;]{\;\text{forget }(h_p)\;}
\cL \simeq [\cF/\cA] \simeq \cS^\#
\xleftarrow[\;\text{strict }\subsetneq\;]{\;\text{full, faithful}\;}
\cS \subset \cU,
\]
where over $T=\Z_5$ the fpqc cover $T\to U=W(\F_{25})$ trivializes the
$\cA$-torsor $\Obs_{-P}$ via $h=[\beta_0]\cdot\mathrm{id}$ ($\ph(b)=-b$),
leaving the nontrivial descent cocycle $(1,-1)\in\cA(U\otimes_T U)$ on the
overlap $U\otimes_T U\cong U\times U$.

\begin{proposition}\label{prop:vertical}
Let $S$ be a perfect $\F_p$-algebra and $t=(-p)^w$. Suppose $F=\beta\,\diag(1,t)$
with $\beta=\mat{a&b\\c&d}\in\GL_2(\Z_p)$, and $K_0=\Z_pe_2$. Put
$\cG_s=\{u\in W(S)^\times:\ph^su=u\}$. The group
$\{g\in\GL_2(W(S)):gF=F\ph(g),\ \ph(g)K_0=K_0\}$ is given by the following
exhaustive list.
\[
\begin{array}{c|c|c}
\text{condition}&\text{group}&\text{elements}\\\hline
b=0&\cG_1^2&\mat{x&0\\ c(x-v)/(a-td)&v},\ x,v\in\cG_1\\[6pt]
b\ne0,\ a+td\ne0&\cG_1&u\cdot\mathrm{id},\ u\in\cG_1\\[6pt]
b\ne0,\ a+td=0&\cG_2&\mat{\ph v&0\\ (d/b)(\ph v-v)&v},\ v\in\cG_2
\end{array}
\]
In the last case $b$ is a unit, so the entry $(d/b)(\ph v-v)$ is integral.
\end{proposition}

\begin{proof}
$\ph$ is bijective on $W(S)$, $W(S)$ is $p$-torsion-free and $p$-adically
complete, and $a,b,c,d,t$ are fixed by $\ph$. Since $\ph(g)$ preserves
$\Z_pe_2$, so does $g$, and $g=\mat{x&0\\z&v}$ with $x,v$ units. The four
entries of $gF=F\ph(g)$ read
\[
a(x-\ph x)=bt\,\ph z,\quad b(x-\ph v)=0,\quad
za+vc=c\,\ph x+dt\,\ph z,\quad zb+vd=d\,\ph v .
\]
If $b=0$, then $a$ and $d$ are units. The first and last equations give
$\ph x=x$ and $\ph v=v$. The third becomes $az-dt\,\ph z=c(x-v)$. The map
$z\mapsto a^{-1}(c(x-v)+dt\,\ph z)$ is a contraction for the $p$-adic
topology, since $t\in p\Z_p$, so the solution is unique. It is
$z=c(x-v)/(a-td)$, because this value is $\ph$-fixed. If $b\ne0$, the
second equation gives $x=\ph v$, and the last gives $bz=d(\ph v-v)$.
Multiply the first equation by $b$, which is not a zero divisor, and
substitute: $(a+td)(\ph v-\ph^2v)=0$. If $a+td\ne0$, then $\ph v=v$, so
$x=v$ and $z=0$, and the third equation holds. If $a+td=0$, then
$\det\beta=-(bc+td^2)$ is a unit, and $a=-td\in p\Z_p$ forces $bc$ to be a
unit. Substituting into the third equation gives
$(bc+td^2)(\ph^2v-v)=0$, so $\ph^2v=v$. Conversely, all three families
satisfy the equations, which we also checked symbolically.
\end{proof}

Proposition~\ref{prop:vertical} imposes preservation of the full Witt
line, stronger than preservation after reduction in $\cA$.
In Example~\ref{ex:sign} the class $\mathrm{ob}(-P)$ is represented by the ratio
$(1,-1)$ of the two pullbacks of $b$. It is nonzero by
Proposition~\ref{prop:torsor}, since $-P\notin\cS(T)$.

%======================================================================

%======================================================================
\section{Scope limits and what an unrelaxed solution would need}\label{sec:viability}
%======================================================================

\subsection{What Part~I leaves open}
The obstructions of Part~I have separate hypotheses. A subterminal source of
the finite \'etale theory forces coincident ordinary morphism legs
(Theorem~\ref{thm:mono}). A local comparison lands in a decomposition group
(Theorem~\ref{thm:loc}). An abelian fundamental group cannot supply the
required non-abelian quotient when $23\in S$ (Theorem~\ref{thm:scaling}). The
homology bound constrains the total contribution of the pieces under the
hypotheses of Theorem~\ref{thm:pieces}. These tests do not classify all
possible bases and do not exclude partial-Frobenius quotients with twisted
legs (Remark~\ref{rem:twisted}).

Two relaxations remain consistent with Part~I:
\begin{enumerate}
\item Keep moving Cartier legs and closed collisions, but build $\Pi$ and the
primes into the base through marked local rings, at the price that crystalline
Frobenius data must be supplied. Sections~\ref{sec:continuum}
and~\ref{sec:rigidity} show that this price is real: without an external
global coupling, local Frobenius data leave a continuum. Part~II develops this
first relaxation.
\item Restrict to a single prime, as in the local geometrization of
Fargues--Scholze \cite{FS}, giving up two-prime collisions and the global
group \textup{(S7)}.
\end{enumerate}

\subsection{What is not claimed in Part~II}\label{sec:notclaimed}
To keep the boundary between proved results and open problems sharp, we record
explicitly what Part~II does \emph{not} establish:
\begin{enumerate}
\item No scheme or algebraic stack with two independent structure maps to
$\Spec R$ is constructed. The independence in Section~\ref{sec:positions} is
supplied by the marked local rings and their residue law
(Remark~\ref{rem:supplied}).
\item No partial Frobenius acts on the cohomology of a moduli space of
closings. Section~\ref{sec:fusion} has only the diagonal Galois action
(Remark~\ref{rem:fusionlimits}).
\item No morphism is constructed from the stack of closings of
Section~\ref{sec:closings} to the incidence space of Section~\ref{sec:fusion}.
\item The reference data $(D_p,F_p,K_{0,p})$ of Section~\ref{sec:closings} are
supplied inputs; they are not derived from the closing.
\item Descent in Section~\ref{sec:closings} is proved only in the rank-two,
one-block form stated there; higher rank, multiple blocks, relative powers of
the test, and finer compatibility conditions on predecessor jets are not
treated.
\end{enumerate}

\end{document}